\documentclass[11pt]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[a4paper,top=3cm,bottom=3cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{amssymb,mathtools,bm,graphicx,microtype}
\usepackage{array,booktabs,tabularx,fancyvrb,upquote}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdfauthor={Mingfang Ji, Tao Xie, Wei Yang},
  pdftitle={Counterexamples to the ORS conjecture for plane curves and HOMFLY homology}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\minorhead}[1]{\par\medskip\noindent\textbf{#1.}\quad\ignorespaces}
\let\mathscr\mathcal
\allowdisplaybreaks[1]
\title[Plane curves and HOMFLY homology]{Counterexamples to the ORS conjecture for plane curves and HOMFLY homology}
\author{Mingfang Ji}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{26113050055@m.fudan.edu.cn}

\author{Tao Xie}
\address{Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China}
\address{School of Computer Science, Peking University, Beijing, China}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Institute of Systems for Advanced Computing, Fudan University, China}
\address{Shanghai Institute of Systems for Open Computing, China}
\address{School of Computer Science and Engineering, Southeast University, Nanjing, China}
\email{taoxie@pku.edu.cn}

\author{Wei Yang}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{yang{\fontencoding{T1}\selectfont\textunderscore}wei@fudan.edu.cn}

\thanks{The authors are listed in alphabetical order.}
\thanks{Mingfang~Ji is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China. Tao~Xie is affiliated with Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China; School of Computer Science, Peking University, Beijing, China; College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Institute of Systems for Advanced Computing, Fudan University, China; Shanghai Institute of Systems for Open Computing, China; and School of Computer Science and Engineering, Southeast University, China. Wei~Yang is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China.}

\date{January 1, 2027}

\begin{document}
% Load the AMS math fonts before microtype processes the title page.
\begingroup\setbox0=\hbox{$\mathbb R \leqslant \mathbb Z$}\endgroup
\begin{abstract}
We compute the discrepancy in the Oblomkov--Rasmussen--Shende
conjecture for a plane curve with six smooth branches in three tangent
directions. In the normalized series the coefficient of $a^0q^{26}t^{17}$
is one on the HOMFLY homology side and zero on the nested Hilbert scheme
side. At $t=q^{-1}$ the difference in degree $a^0$ is $q^9/(1-q)$.
Successive projections of lattices give the geometric specialization
for any number of smooth branches. On the link side a single relation
in a module of polynomials produces the odd homology class.
The same curve gives a counterexample to the link versus Quot comparison
of Kivinen and Trinh. A ten-branch example gives a strict inequality
in every Hochschild degree.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

The link of a plane curve singularity and the Hilbert schemes of its local
ring give two ways to attach a series to the singularity. Oblomkov,
Rasmussen and Shende (ORS) \cite[Conjecture~2]{ors} conjectured that the
triply graded homology of the link determines the virtual weight polynomials
of the nested Hilbert schemes through the identity~\eqref{os:ors}.
Kivinen and Trinh (KT) \cite[Conjecture~4]{kt} proposed a related identity
using Quot schemes of the normalization. Su~\cite[Theorem~1.2 and Corollary~1.3]{su}
gives a counterexample to both identities for the single branch
$x=u^{32}$, $y=u^{56}+u^{115}$. We study their failure when every
branch is smooth. We compute the exact discrepancy in the lowest
Hochschild degree after specialization and exhibit a discrepancy
in a single tridegree before specialization.

Let $\mathrm{FT}_n=(\sigma_1\cdots\sigma_{n-1})^n$ be the positive full twist.
Consider the germ $C$ at the origin and the positive braid $\beta$ given by
\[
  C\colon\ \prod_{c=0}^2(Y-cX)(Y-cX-X^2)=0,
  \qquad \beta=\mathrm{FT}_6\sigma_1^2\sigma_3^2\sigma_5^2.
\]
The two branches with slope $c$ have contact order two. Every other pair
meets transversely. The link of $C$ is the closure of $\beta$
(Corollary~\ref{exlink:main}). Write $\mathcal P_C$ for the unreduced link
series multiplied by $(q/a)^{\mu-1}$ and $\mathcal W_C$ for the Hilbert
scheme series in~\eqref{os:ors}.

\begin{thm}\label{intro:main}
For this germ,
\[
  [a^0]\bigl(\mathcal P_C(a,q,q^{-1})-\mathcal W_C(a,q,q^{-1})\bigr)
       =\frac{q^9}{1-q}.
\]
In particular the coefficients of $a^0q^{10}$ are $253$ and $252$,
respectively.
\end{thm}

The strict inequality already follows from a finite calculation.
On the Hilbert scheme side, the coefficient of $a^0$ specializes to
$(1-q^2)^{-6}$, whose coefficient of $q^{10}$ is $\binom{10}{5}=252$.
On the link side, we set the six parameters of the complex equal to
zero before taking homology. Freeness of a module in degree five would
require at least $91$ independent vectors in an evaluation space of
dimension $90$. This failure of freeness forces at least one extra
homology class on the diagonal $Q+T=10$. Determining the entire
difference requires computing the relation responsible for this class
and following it through specialization.

The link class responsible for the extra term at $q^9$ has unreduced
degree $a^{30}q^{-4}t^{17}$. After normalization it contributes one
to the coefficient of $a^0q^{26}t^{17}$. The geometric coefficient is
the virtual weight-$17$ coefficient of the ordinary Hilbert scheme of
colength $13$. It is even by Hodge symmetry, and the calculation outlined
in Appendix~\ref{app:lean} gives its value zero.

\subsection{Relation to earlier work}
For the irreducible branch considered by Su, the link coefficient in
Hochschild degree zero at $t=1$ exceeds the geometric coefficient by
at least $58\,140$ for
every colength $\ell\ge2118$ \cite[Theorem~1.2]{su}.
Ercan~\cite[Theorems~A and B, Corollary~5.3]{erc-as} exhibits odd
homology in Hochschild degree zero and disproves the KT identity for
a family that includes the six branches $Y=c_iX^{w_i}$, with distinct
nonzero $c_i$ and $w=(6,6,4,4,2,2)$. The contacts in that example
are $\min(w_i,w_j)$. Ercan also observes that ORS would force every link coefficient at
$a^0$ and odd $t$-degree to be even
\cite[p.~12]{erc-as}. Our three disjoint tangent pairs give a different
contact pattern. The class of multiplicity one exhibited here violates this
necessary condition.

At $t=-1$ the ORS identity specializes to the Euler characteristic
formula of Oblomkov and Shende~\cite[Conjectures~2 and~$2'$]{os},
proved by Maulik~\cite[Theorem~1.1]{mau}. For torus branches
$y^n=x^m$ with $\gcd(m,n)=1$, see \cite[Corollary~15]{ors} for
$n=2$ and \cite[Theorem~6]{kt} for $n=3$. Kivinen states the
general coprime case in \cite[Corollary~2.3]{kiv} and notes a gap
in the cited proof of the parabolic Macdonald formula
\cite[p.~7, footnote~2]{kiv}. Our comparisons use neither this
formula nor the conjectural Hilb-versus-Quot identity.

Chen~\cite[Section~3]{chen} studies impurity for a split example
with three tangent pairs of contact order five. The contact order
within each pair here is two. Our argument uses virtual weight
polynomials and requires no purity hypothesis.

\subsection{Outline of the proof}
Sections~\ref{os:question}--\ref{os:peel} give the geometric calculation
for smooth branches. The two finite calculations in Section~\ref{neg:check}
establish the bounds used in Section~\ref{neg:rank} to prove
Theorem~\ref{neg:main}. Section~\ref{exlink:sec} transfers the obstruction
to ordinary link homology. This gives the strict inequality in
Corollary~\ref{os:krfail}. Sections~\ref{neg:tor} and~\ref{ekr:sec}
determine the exceptional relation and the odd generator.
Corollary~\ref{os:exactdiff} then proves Theorem~\ref{intro:main}.
Section~\ref{os:kt4} treats the Quot comparison by torus fixed points.
The calculation for the ten-branch curve in Corollary~\ref{exlink:ten}
gives inequalities in every Hochschild degree.

Appendix~\ref{app:calculations} gives the programs for the finite
calculations. Appendix~\ref{app:lean} relates the statements of the paper
to their proofs in Lean~4.

\section{The conjecture and a test by specialization}\label{os:question}
Let $C$ be a reduced complex plane curve singularity with complete local ring $B$, maximal ideal $\mathfrak m$, Milnor number $\mu$ and link $K_C$ with its complex orientation. Let $\mathcal H^{\ell,r}$ parametrize nested ideals
\[
 B\supseteq I\supseteq J\supseteq\mathfrak m I,\qquad
     \dim_{\mathbb C} B/I=\ell,\quad \dim_{\mathbb C} I/J=r .
\]
This is the incidence convention of \cite[Conjecture~2]{os}.
For fixed $I$, the quotient $I/J$ factors through $I/\mathfrak m I$,
as in the Grassmannian calculation following \cite[Conjecture~2]{ors}.
Write $W(U;t)=\sum_{i,d}(-1)^{i+d}t^d\dim\operatorname{Gr}^W_d H_c^i(U;\mathbb Q)$. It is additive over constructible strata and multiplicative for products, with $\mathbb L=W(\mathbb A^1;t)=t^2$. We use the reduced structures on all parameter spaces.

Oblomkov, Rasmussen and Shende \cite[Conjecture~2]{ors} predict the following identity for the Poincar\'e series of unreduced triply graded HOMFLY homology,
\begin{equation}\label{os:ors}
 \underbrace{(q/a)^{\mu-1}\overline{\mathcal P}_{K_C,\mathrm{ORS}}(a,q,t)}
                _{\mathcal P_C(a,q,t)}
 =
 \underbrace{\sum_{\ell,r\ge0}q^{2\ell}a^{2r}t^{r^2}
        W(\mathcal H^{\ell,r};t)}_{\mathcal W_C(a,q,t)}.
\end{equation}
This includes their nonnested formula obtained by taking the lowest $a$-degree. All coefficients are in characteristic zero. We show failure even at $a^0$.

Suppose all $n$ branches of $C$ are smooth. Choose a transverse coordinate $X$ and write the branches as distinct convergent graphs $Y=\lambda_i(X)$ with $\lambda_i\in X\mathbb C\{X\}$. For the lattice calculation we use their images in $X\mathbb C[[X]]$. A loop around zero gives a pure braid $\beta$ on $n$ strands with writhe $e$. Set
\[
 s_{ih}=\operatorname{ord}_X(\lambda_i-\lambda_h),\qquad
 \delta=\sum_{i<h}s_{ih}.
\]
Pairwise linking numbers are winding numbers of the differences, so $e=2\delta$. The plane curve Milnor formula \cite[Theorem~10.5]{mil} gives $\mu-1=2\delta-n=e-n$. Our six-branch example has $n=6,\ e=36,\ \mu=31$.

\begin{thm}\label{os:special}
If all branches are smooth, then for $0\le r\le n$,
\[
 \boxed{\quad
 [a^{2r}]\mathcal W_C(a,q,q^{-1})
       =\binom nr\frac{q^{-r}}{(1-q^2)^n}\quad}.
\]
We use formal Laurent expansion at $q=0$ with finitely many contributions per coefficient.
\end{thm}

\minorhead{Structure of the proof}
We prove this directly on lattices in the next two sections. First rescale the ideals branch by branch in the normalization, reducing the infinite series to the weight polynomial of a finite type space. Then calculate that polynomial one branch at a time. Neither step requires purity of affine Springer fibers or the Hilb versus Quot conjecture.

The substitution sums on diagonals of fixed $q$-degree minus $t$-degree. For $n=6,r=0$ the coefficient of degree ten is exactly $\binom{6+5-1}{5}=252$. Section~\ref{os:dict} identifies the same diagonal on the link side with the dimension of unnormalized Khovanov--Rozansky homology in $Q+T=10$ and Hochschild degree zero. Thus a lower bound suffices.

\section{Reducing the ideal series to a space of finite type}\label{os:units}

Set $O=\mathbb C[[X]]$, $F=\mathbb C((X))$, $S=O^n$ the normalization, and $Y=\operatorname{diag}(\lambda_i)$. View $B=O[Y]$ inside $S$. The Vandermonde determinant on $1,Y,\ldots,Y^{n-1}$ gives $\dim S/B=\delta$. Let $\mathfrak c=(B:S)$ be the conductor. For a $B$-lattice $M$ put $M^\vee=(B:M)\subset F^n$. This is its $O$-dual for the pairing taking the $Y^{n-1}$ coefficient of a product. Indeed on $B$ the pairing matrix has antidiagonal entries one and zeros on one side, so $B$ is self-dual. If an element pairs integrally with $M$, then its products with $M$ lie in $B$ since $BM=M$. Thus $S^\vee=\mathfrak c$, $\mathfrak c^\vee=S$, $\dim S/\mathfrak c=2\delta$ and duality preserves lengths between nested lattices.

Let $Z_{c,r}$ parametrize $(M,U)$ with
\[
 M\subseteq S,\qquad BM=M,\qquad SM=S,\qquad \dim S/M=c ,
\]
\[
 U\subseteq\ker(Y:M/XM\to M/XM),\quad \dim U=r .
\]
Since $SM=S$ gives $\mathfrak c=\mathfrak c SM\subseteq M$, these varieties have finite type, with $0\le c\le2\delta$. Put $Z_r=\coprod_c Z_{c,r}$. In the original nested problem, for fixed $I$ the choice of $J$ amounts to an $r$-dimensional quotient of $I/\mathfrak m I$. This space is the cokernel of $Y$ on $I/XI$, so has the dimension of its kernel. After rank stratification, quotients and subspaces of the kernel give Zariski locally trivial Grassmann bundles with the same fibers and thus the same weight polynomial. No natural isomorphism of kernel and cokernel is required.

For $r=0$ the condition $SM=S$ picks out the fundamental domain
of Kivinen and Trinh~\cite[Lemmas~2.4 and~2.5]{kt} in colength $c$.
For the finite-field analogue of the next identity in this unflagged
case, see Yun~\cite[Remark~2.4 and Theorem~2.5(2)]{yun}.

\begin{lem}\label{os:volume}
In the Laurent series ring in $t^{-1}$ we have
\[
 \sum_{\ell\ge0}\mathbb L^{-\ell} W(\mathcal H^{\ell,r};t)
 =\mathbb L^{-\delta}(1-\mathbb L^{-1})^{-n} W(Z_r;t).
\]
\end{lem}

\begin{proof}
Write each ideal uniquely as $I=X^u M$ for $u\in\mathbb Z_{\ge0}^n$, where $X^u$ acts coordinatewise, $SM=S$ and $u_i$ is the least order in the $i$th projection. Then $I\subset B$ is equivalent to $X^u\in M^\vee$ and $\ell=|u|+c-\delta$ for $|u|=\sum u_i$. Fixing $u$ is constructible, with multiplication and division by the fixed powers giving algebraic isomorphisms between finite truncations. Write $Z_{c,r}(u)$ for the locus $X^u\in M^\vee$ in $Z_{c,r}$. As scaling preserves the operator on $M/XM$, the Grassmann bundle comparison gives
\[
 \sum_{\ell\ge0}\mathbb L^{-\ell} W(\mathcal H^{\ell,r};t)
    = \sum_{c,u}\mathbb L^{\delta-c-|u|}W(Z_{c,r}(u);t).
\]
Take $N$ large enough that $X^NS\subseteq\mathfrak c$. Since $\mathfrak c\subseteq M^\vee\subseteq S$, $Z_{c,r}(u)$ depends only on the $\min(u_i,N)$, proving coefficientwise well-definedness.

Now consider the incidence variety
\[
 \mathcal E_{c,r}=\{(M,U,v):(M,U)\in Z_{c,r},
                      \ v\in M^\vee/X^NS\}.
\]
Since $\dim S/M^\vee=2\delta-c$ the projection is a vector bundle of rank $nN-2\delta+c$. In a fixed truncation one takes orthogonal complements to obtain dual lattices. Indeed the $X^{-1}$ coefficient of the pairing gives perfect duality on $S/\mathfrak c$ since $S^\vee=\mathfrak c$. Take the orthogonal complement of $M/\mathfrak c$ and pull it back along $S/X^NS\to S/\mathfrak c$ to obtain the subbundle.
Alternatively stratify by coordinate orders $b_i$ of $v$ modulo $X^N$, assigning order $N$ to zero. Write $v=gX^b\bmod X^N$ with $g$ a coordinatewise unit. Choose $g$ algebraically on each stratum by dividing nonzero coordinates by the leading power and padding with zeros, using one for the others. Then $v\in M^\vee/X^NS$ becomes $X^b\in(gM)^\vee$, with $U$ transformed to $gU$. Thus the family over the $v$ stratum is the product with $Z_{c,r}(b)$.

Divide the weight polynomial of the $v$ coordinates by $\mathbb L^{nN}$. Each $b_i<N$ contributes $(1-\mathbb L^{-1})\mathbb L^{-b_i}$ and each $b_i=N$ contributes $\mathbb L^{-N}=(1-\mathbb L^{-1})\sum_{j\ge N}\mathbb L^{-j}$. Comparing the calculations gives
\[
 \mathbb L^{c-2\delta}W(Z_{c,r};t)
 =(1-\mathbb L^{-1})^n\sum_{u\ge0}\mathbb L^{-|u|}W(Z_{c,r}(u);t).
\]
Multiply by $\mathbb L^{\delta-c}$ and sum over $c$.
\end{proof}

One can also recover the lemma from the symmetry in
\cite[Proposition~3]{ors}. Indeed, put
$N_r(z;t)=(1-z)^n\sum_{\ell\ge0}z^\ell W(\mathcal H^{\ell,r};t)$.
The truncation at $N$ above shows that $N_r$ is a polynomial in $z$.
At $z=1$ only the region $u_i\ge N$ for all $i$ contributes, so
$N_r(1;t)=W(Z_r;t)$. Since $\mu-1+n=2\delta$, the ORS symmetry
under $q\mapsto 1/(qt)$, with $z=q^2$, gives
$N_r(t^{-2};t)=t^{-2\delta}N_r(1;t)$.
For stabilization beyond the conductor for ordinary ideals, see also
Bejleri, Ranganathan and Vakil~\cite[Theorem~5.1]{brv}.

\section{A branch-by-branch calculation}\label{os:peel}

For a related factorization over a local field, compare the Levi
product formula for orbital symmetric functions of Kivinen and
Tsai~\cite[Corollary~5.50]{kts}. In the split case the determinant
factor is the residue-field cardinality raised to
$\sum_{i<j}s_{ij}$. We calculate the virtual weight polynomial
directly over $\mathbb C$.

\begin{prop}\label{os:z}
For $0\le r\le n$ we have
\[
                     W(Z_r;t)=\binom nr\mathbb L^{\delta-\binom r2}.
\]
\end{prop}
\begin{proof}
For $n=1$ the lattice is $O$, giving one point for each of $r=0,1$. For $n>1$ separate the final coordinate and use primes on objects for the first $n-1$ coordinates. Given $(M,U)$ the projection $M'$ satisfies $S'M'=S'$. Write $M\cap Fe_n=X^hOe_n$. Multiply the last coordinate by $X^{-h}$ to obtain a lattice $\widetilde M$ meeting the final axis in $O$ and still projecting to $M'$. Conversely for such $\widetilde M$ the last projection is $X^{-h}O$ with $h\ge0$. Multiply by $X^h$ to recover $M$. Apply the same operation to $U$. This is an algebraic isomorphism on each $h$ stratum.

Set $P=Y'-\lambda_n$ and $d=\sum_{i<n}s_{in}$. For fixed $M'$ the possible $\widetilde M$ are inverse images of graphs,
\[
 \widetilde M_f
       =\{(v,w)\in M'\oplus F:w\bmod O=f(v)\},\qquad
 f\in D^*=\operatorname{Hom}_O(D,F/O),\quad D=M'/PM'.
\]
Here $f(v)$ denotes the value of $f$ on the class of $v$ in $D$. Stability under $Y$ is precisely the condition that the map on $M'$ vanish on $PM'$. The operator $P$ is injective on $M'$ with determinant of order $d$, so $\dim_{\mathbb C}D=d$. Pairing by the $X^{-1}$ coefficient identifies $D^*$ with the complex linear dual of $D$. Thus $f$ ranges over affine $d$-space. Also $h\le d$, giving only finitely many strata.

Reduction modulo $X$ gives an exact sequence
\[
 0\longrightarrow \mathbb C e_n
 \longrightarrow V=\widetilde M_f/X\widetilde M_f
 \longrightarrow V'=M'/XM' \longrightarrow0 .
\]
On the left $Y$ is zero. Lift $v\in\ker(Y'|V')$ and apply $Y$, obtaining a scalar $\partial_f(v)$ in the left term. As $f$ varies this gives every linear functional on $\ker(Y'|V')$. Indeed lift $v$ to $v_0\in M'$ and write $Pv_0=Xz$. Then
\[
     v\longmapsto z\bmod PM'
       \quad\text{defines}\quad \ker(Y'|V')\xrightarrow{\sim}D[X],
       \qquad D[X]=\ker(X:D\to D).
\]
This map is well-defined, injective by injectivity of $P$ and surjective since $Xz\in PM'$ for classes in $D[X]$. For a graph lift $(v_0,w)$, applying $Y-\lambda_n$ gives $(Xz,0)$. Subtract $X(z,w_z)$ with $w_z\bmod O=f(z)$ to get $(0,-Xw_z)$. Thus $\partial_f(v)$ is the $X^{-1}$ coefficient of $-f(z)$. By extension of linear functionals, requiring vanishing on a given $u$-dimensional subspace of $\ker(Y'|V')$ imposes exactly $u$ independent conditions.

Separate cases according as $U$ contains $\mathbb C e_n$ or not. If so, $U$ is the full inverse image of $U'\subseteq\ker(Y'|V')$ of dimension $r-1$. Then $YU=0$ means $\partial_f(U')=0$, giving contribution $\mathbb L^{d-r+1}W(Z'_{r-1};t)$. Otherwise $U'$ has dimension $r$. Lifting imposes $r$ independent conditions on $f$. When they hold, the subspace lifts form an affine space of dimension $r$ and each is killed by $Y$, contributing $\mathbb L^d W(Z'_r;t)$.
The bound $h\le d$ and the conductor bound for $M'$ give a common finite truncation. Stratify the base by the ranks of the defining matrices, including $X$ on $D$. The kernels and quotients above are then vector bundles. Restriction of functionals to the tautological subbundle with fiber $U'$ is surjective on every fiber, so its kernel is a vector bundle. In the case $\mathbb C e_n\not\subset U$, the lifts form a torsor under $\operatorname{Hom}(U',\mathbb C e_n)$, locally trivial by a local splitting of the exact sequence. We sum over $h$ before counting $\widetilde M$, so do not require each family of lifts to remain an affine bundle for fixed $h$.

Taking out-of-range $Z'_j$ empty, we obtain
\[
 W(Z_r;t)=\mathbb L^d W(Z'_r;t)
                 +\mathbb L^{d-r+1}W(Z'_{r-1};t).
\]
Since $\delta=\delta'+d$, induction reduces this to the binomial recursion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{os:special}]
Combine Lemma~\ref{os:volume} with Proposition~\ref{os:z}, substitute $t=q^{-1}$ and include the factor $q^{-r^2}$ to obtain
\[
 q^{-r^2} \binom nr
       q^{2\binom r2}(1-q^2)^{-n}
       =\binom nr q^{-r}(1-q^2)^{-n}.
\]
\end{proof}

\section{The algebraic obstruction for three pairs of branches}
Set $x_6=y_6=0$. In two sets of difference variables put
\[
 R=\mathbb Q[y_1,\ldots,y_5],\qquad
 A=\mathbb Q[x_1,\ldots,x_5],\qquad
 \Delta=\prod_{i<j}(y_i-y_j)^{s_{ij}} .
\]
Here $s_{ij}$ denotes the contact order of branches $i,j$ of the curve above, ordered by $c=0,1,2$ with the line first in each pair. Define
\[
 \mathscr J=\bigcap_{1\le i<j\le6}
       (x_i-x_j,y_i-y_j)^{s_{ij}}\subseteq A\otimes_{\mathbb Q}R .
\]
Write $\mathscr J_a$ for the part of $x$-degree $a$ and $\mathscr J_{a,b}$ for its component of $y$-degree $b$. Each $\mathscr J_a$ is a finitely generated graded $R$-module.

For constant multiplicity $d$, Haiman~\cite[Proposition~3.8.1 and Corollary~3.8.3]{hai}
identifies the intersection in the full polynomial ring with the $d$th
power of the alternating ideal and proves freeness over the $y$-ring.
Turner~\cite[Conjecture~1.13]{turner} considers $s_{ij}=\min(d_i,d_j)$.
There the edges with $s_{ij}\ge2$ form a complete graph on the indices
with $d_i\ge2$. In our example those edges form a matching of size three.

\begin{thm}\label{neg:main}
The $R$-module $\mathscr J_5$ is not free.
\end{thm}
If free as an ungraded module, it admits a homogeneous basis. Indeed lift a homogeneous basis modulo the homogeneous maximal ideal. Graded Nakayama gives a surjection, which is an isomorphism since the ranks are equal and the source is torsion-free. Thus it suffices to exclude homogeneous bases.

\section{Freeness would require dimension at least ninety-one}\label{neg:rank}

For the six branches,
\[
  s_{12}=s_{34}=s_{56}=2,\quad
  s_{ij}=1\ \text{otherwise},\qquad \delta=\sum_{i<j}s_{ij}=18 .
\]
Write $I_{ij}=(x_i-x_j,y_i-y_j)$ and retain $x_6=y_6=0$.

Consider all six-by-six determinants
\[
        D_{\mathbf p,\mathbf q}
            =\det(x_i^{p_j}y_i^{q_j})_{1\le i,j\le6},
        \qquad p_j,q_j\ge0.
\]
Let $\mathscr P$ be the ideal generated by these determinants times $I_{12}I_{34}I_{56}$. Each determinant vanishes when the $i$th and $j$th points coincide, so
\[
                         \mathscr P\subseteq\mathscr J .
\]
Both ideals are invariant under simultaneous interchange of $x_i$ and $y_i$ for all $i$. We begin with the inclusion and this symmetry alone, without assuming a general equality of product and intersection.

\subsection{A criterion for a candidate basis}

Expand a polynomial of $x$-degree $a$ in monomials as a vector over $R$ of length $N_a=\binom{a+4}{4}$. For $i<j$ set
\[
 e_{ij}(a)=\sum_{h=0}^{\min(a,s_{ij}-1)}
       (s_{ij}-h)\binom{a-h+3}{3},\qquad
 B_a=\sum_{i<j} e_{ij}(a)
     =18\binom{a+3}{3}+3\binom{a+2}{3}.
\]
\begin{lem}\label{neg:det}
Given $N_a$ vectors in $\mathscr J_a$ homogeneous in $y$ with nonzero determinant, the sum of their $y$-degrees is at least $B_a$. Equality implies that they form an $R$-basis of $\mathscr J_a$.
\end{lem}
\begin{proof}
Make an invertible linear change in the $x$ variables with $x_i-x_j$ first. There are $\binom{a-h+3}{3}$ monomials with exponent $h$ in that variable. Each corresponding coefficient is divisible by $(y_i-y_j)^{(s_{ij}-h)_+}$. The determinant is therefore divisible by
\[
                      D_a=\prod_{i<j}(y_i-y_j)^{e_{ij}(a)}
\]
since factors for different edges are nonassociate. At equality of degrees the determinant is a nonzero constant times $D_a$. Replacing one column by any vector of $\mathscr J_a$ leaves the determinant divisible by $D_a$, so Cramer's rule gives polynomial coefficients.
\end{proof}

\begin{lem}[Finite computation]\label{neg:data}
For $a=6,7,8,9$ there are $N_a$ vectors in $\mathscr P_a$ homogeneous in $y$ with nonzero determinant and sum of degrees $B_a$. The counts of vectors of degree at most five are
\[
\begin{array}{c|r|r|rrr|r}
 a& N_a&B_a& b=3&b=4&b=5&\dim\mathscr J_{a,5}\\ \hline
 6&210&1680&0&0&3&3\\
 7&330&2412&0&1&26&31\\
 8&495&3330&0&16&85&165\\
 9&715&4455&5&64&182&577
\end{array}
\]
There are none of degree below three. The values of $\mathscr P_{5,9}$ at $y=(1,2,3,4,5,0)$ span a space of dimension $90$.
\end{lem}

Section~\ref{neg:check} proves the lemma by two independent finite calculations. The last column follows from Lemma~\ref{neg:det}, each basis vector of degree $b\le5$ contributing $\binom{9-b}{4}$. For example at $a=9$ we obtain $5\cdot15+64\cdot5+182=577$.

\subsection{Interchanging the degrees}

\begin{proof}[Proof of Theorem~\ref{neg:main}]
The two lemmas give $\mathscr P_a=\mathscr J_a$ for $a=6,7,8,9$. Interchanging variables yields
\[
 \mathscr J_{5,9}=\mathscr P_{5,9},\qquad
 (h_6,h_7,h_8,h_9)=(3,31,165,577),
 \quad h_b=\dim_{\mathbb Q}\mathscr J_{5,b}.
\]
Thus the rank $90$ applies to all of $\mathscr J_{5,9}$. A search within a partial generating set alone would give no upper bound.

Suppose $\mathscr J_5$ admits a homogeneous basis of $y$-degrees $d_i$. Then
\[
 \sum_i t^{d_i}=(1-t)^5\sum_{b\ge0}h_b t^b .
\]
The coordinates of $y=(1,2,3,4,5,0)$ are distinct, so $\Delta$ is nonzero there. Inverting $\Delta$ gives the whole ambient free module, hence the basis vectors remain linearly independent upon evaluation. The values in degree nine are spanned by evaluations of basis vectors of degrees $d_i\le9$, since multiplication by $y_1^{9-d_i}$ fills the missing degree without changing the value. The dimension is therefore
\[
 \begin{aligned}
 \#\{i:d_i\le9\}
   &=[t^9](1-t)^4\sum_{b\ge0}h_b t^b\\
   &=577-4\cdot165+6\cdot31-4\cdot3+h_5\\
   &=91+h_5\ \ge91.
 \end{aligned}
\]
This contradicts the dimension $90$, proving nonfreeness of $\mathscr J_5$.
\end{proof}

In fact $h_5=0$ because a nonzero element has five linearly independent multiples by the individual variables, whereas $h_6=3$. The components of degree $b<5$ vanish as well.

\section{Verifying the two finite calculations}\label{neg:check}

We prove Lemma~\ref{neg:data}. The first calculation needs only sufficiently many independent vectors. The second must account for the whole space.

\subsection{A lower bound and homogeneous determinants}

Integer vectors independent modulo a prime have nonzero determinant in characteristic zero. Use $p=65521$ and $y=(1,2,3,4,5,0)$. Only the search for independent vectors uses reduction modulo a prime.

As the sixth point is the origin, a nonzero determinant requires a constant column and five distinct remaining columns. Expanding along that column gives, up to a common sign, a determinant of order five with terms
\[
   \operatorname{sgn}(\sigma)
       \prod_{i=1}^5 x_i^{p_{\sigma(i)}}y_i^{q_{\sigma(i)}} ,
    \qquad \sigma\in\mathfrak S_5 .
\]
Take candidate monomial columns of total degrees one through five, ordered first by total degree and then by increasing $x$-degree. Select five with $p_r+q_r\le r$ at the $r$th column, starting at one. This filter merely reduces the search. For each determinant choose any subset $E$ of edges $12,34,56$ and multiply by
\[
       \prod_{ij\in E}(x_i-x_j)
          \prod_{ij\notin E,\ ij\in\{12,34,56\}}(y_i-y_j).
\]
The bidegree is $(a,b)=(\sum p_i+|E|,\sum q_i+3-|E|)$. The second product gives a nonzero scalar on evaluation and may be omitted while still counting its degree toward $b$. Write each $x$-polynomial as a coefficient vector on the $N_a$ monomials.

Proceed through $a=0,\ldots,9$. Besides the candidates of $x$-degree $a$, use the homogeneous vectors selected in the preceding degree times each $x_i$ for $i\le5$. Insert the rows into Gaussian elimination in increasing order of $b$, recording $b$ for each rank increase. Stop at full rank.

\minorhead{Homogeneous lifts after elimination}
To lift a row with omitted $y$-factors, restore their product and multiply by an integer representing the inverse of its value modulo $p$. When subtracting a multiple of a row of degree $b'\le b$ from one of degree $b$, multiply the lower polynomial first by $y_1^{b-b'}$. This preserves evaluation at the chosen point. Lift every field element, including inverses for pivot normalization, by any integer representative. Thus each pivot row lifts to an integer polynomial in $\mathscr P$ of the assigned bidegree. This remains true when using reduced rows in the next $x$-degree.

\minorhead{Pivot data}
Here $b^h$ means $h$ rows of $y$-degree $b$, with exponent one omitted.
{\small
\[
\begin{array}{c|r|r|r|l}
 a&\text{Rank}&\sum b&B_a&\text{Degrees of pivot rows}\\\hline
0&1&18&18&18\\
1&5&75&75&13,14,15,16,17\\
2&15&192&192&10,11,12^5,13^4,14^2,15,16\\
3&35&390&390&9^5,10^7,11^8,12^{11},13^2,14,15\\
4&70&690&690&7,8^{11},9^{19},10^{18},11^{11},12^8,13,14\\
5&126&1114&1113&6^3,7^{16},8^{40},9^{31},10^{20},11^8,12^7,13\\
6&210&1680&1680&5^3,6^{24},7^{55},8^{68},9^{29},10^{17},11^7,12^7\\
7&330&2412&2412&4,5^{26},6^{75},7^{99},8^{74},9^{26},10^{16},11^7,12^6\\
8&495&3330&3330&4^{16},5^{85},6^{143},7^{124},8^{74},9^{25},10^{16},11^6,12^6\\
9&715&4455&4455&3^5,4^{64},5^{182},6^{199},7^{137},8^{76},9^{25},10^{15},11^6,12^6
\end{array}
\]}
All ranks equal $\binom{a+4}4$. The excess one at $a=5$ is used later. The argument above never assumes that these rows form a module basis.

\subsection{An upper bound in characteristic zero}

Fix $(a,b)=(5,9)$. Apart from the constant column it suffices to take five distinct nonconstant columns with $0\le p_i\le5,\ 0\le q_i\le9$, $\sum p_i\le5$ and $\sum q_i\le9$. There are $555$ unordered choices. Remove the earlier filter on the $r$th column. Again choose a subset $E$ of the three edges. Set $d=\sum p_i+|E|,\ b'=\sum q_i+3-|E|$. Retain $d\le5,\ b'\le9$ and multiply by every $x$-monomial of degree $5-d$. At the specified point all $y$-monomials filling the degree to nine give scalar multiples, and $y_1^{9-b'}$ gives one. These rows span the full evaluation space of $\mathscr P_{5,9}$.

Use integer elimination. If the pivot and the corresponding entry of the row to be reduced are $u,v$, take $g=\gcd(u,v)$. Multiply the row by $u/g$ and subtract $v/g$ times the pivot row. One may divide out common factors within any row. This preserves rational rank and requires neither a numerical tolerance nor assumptions on primes. The counts are
\[
\begin{array}{c|rrrrr}
 b'&0\text{ to }5&6&7&8&9\\\hline
 \text{New rows}&0&3&24&113&354\\
 \text{Cumulative rank}&0&3&19&59&90
\end{array}
\]
This rational matrix of $494$ rows and $126$ columns has rank $90$, completing the two checks.

\subsection{Reproducing the checks}

Save the appendix listings under the indicated filenames. With Python 3.10 or later, assertions enabled, run the following standard-library scripts.
\begin{verbatim}
python3 -B lower.py
python3 -B rank90.py
\end{verbatim}
The first packs each row into a nonnegative integer with $48$ bits per entry. Initial entries and normalized pivots are smaller than $p$. At most $715$ multiples are added to a row in one pass, so $p+715p^2<2^{48}$ excludes carries. The second script repeats the computation at $(1,-1,2,-2,3,0)$. An independent check in \texttt{extra\_low.cpp} uses prime $1009$, point $(2,5,7,11,3,0)$, a different candidate filter and a different pivot order.
\begin{verbatim}
g++ -O2 -std=c++17 extra_low.cpp -o extra_low
./extra_low
\end{verbatim}
Each elimination coordinate is below $1009+715\cdot1009^2<2^{31}$, within signed $32$-bit range. The contradiction does not require this third program.

\section{The excess of one determines a unique relation}\label{neg:tor}

To compute link homology precisely we return to the six-branch example with polynomial rings $A,R$ in five variables each. Put $k=R/(y_1,\ldots,y_5)$.
\begin{thm}\label{neg:Tor}
Let $T_q=\operatorname{Tor}_q^R(\mathscr J,k)$, counting each exterior generator as one $y$-degree. In positive homological degrees the only nonzero component is
\[
                           (T_1)_{5,10}=\mathbb Q .
\]
In particular each $x_i$ kills $T_1$.
\end{thm}

\subsection{A free resolution in degree five}

Let $F$ be the free module spanned by the $126$ homogeneous lifts for $a=5$ in the table of Section~\ref{neg:check}. Set $M=\mathscr J_5$. Their nonzero determinant equals $D_5 L$ for a nonzero linear form $L$ in $y$. The column replacement argument gives $LM\subseteq F$.

At the height-one prime $(L)$, the determinant of $M_{(L)}$ has order exactly $\operatorname{ord}_L D_5$. Indeed if $L$ is proportional to an edge difference, only that edge condition remains, and the coordinates in the proof of Lemma~\ref{neg:det} give a basis term by term. Otherwise the localization is the entire free module. Thus $M_{(L)}/F_{(L)}$ has length one. At all other height-one primes $M$ and $F$ agree.

To determine the quotient also in higher codimension let $U$ impose only the condition for an edge difference proportional to $L$, or be the whole ambient free module if there is no such edge. Then $U$ is free over $R$ and $U_{(L)}=M_{(L)}$. Multiplication by $L$ followed by reduction gives
\[
 M/F \ \longrightarrow\
              \ker\big(F/LF\longrightarrow U/LU\big).
\]
This is an isomorphism increasing degree by one. Injectivity is immediate. For $f\in F\cap LU$ we have $f/L\in M_{(L)}$ and also membership in the respective localizations of $M$ at other height-one primes. Their intersection is $M$, as one sees from primariness of each power of an edge ideal. Thus $f/L\in M$, proving surjectivity.

The right side is a rank-one kernel of a map between free modules over the polynomial ring $R/(L)$. It is free. Take a kernel vector over the fraction field, clear denominators and divide by the greatest common divisor of all coordinates. All elements of the kernel are polynomial multiples of this primitive vector. A homogeneous generator exists by graded Nakayama. Thus $M/F$ is a graded shift of $R/(L)$. The table gives
\[
 \dim F_8=3\cdot15+16\cdot5+40=165,\qquad
 \dim F_9=3\cdot35+16\cdot15+40\cdot5+31=576 .
\]
Since $\dim M_8=165$ and $\dim M_9=577$, the quotient generator has degree nine. Lifting it to $v$ gives a free resolution
\[
      0\longrightarrow R(-10)\longrightarrow
            F\oplus R(-9)\longrightarrow M\longrightarrow0 ,
\]
with the sole relation from $Lv\in F$, where parentheses denote grading shifts. No coefficient of the relation is a nonzero constant, as elimination of a generator would give freeness, contradicting Section~\ref{neg:rank}. Thus in positive degrees the only Tor of $M$ is one-dimensional in homological degree one and internal degree ten.

\subsection{Excluding exceptions in higher degree}

\begin{proof}[Proof of Theorem~\ref{neg:Tor}]
First prove that the difference ideal for each proper subset of the branches is free over its own $y$-ring. Here we need only the freeness at $a=9$ from the table.

For a proper nonempty subset $B$, invert all $y$-differences whose edges do not lie entirely in $B$. Only the difference ideal conditions for $B$ remain. Choose a base point in $B$ and take its internal difference variables as part of the coordinates. The extension from the smaller $y$-polynomial ring to this localization is faithfully flat. Indeed over every residue field the other coordinates can be chosen distinct and avoiding finitely many existing values. This works directly if the base point is the sixth point. If the sixth point lies outside $B$, first translate $B$ so all its coordinates are nonzero, then choose the other free variables. Since at least one extra $x$-variable remains, the pieces of $x$-degrees zero through nine of the smaller ideal each occur after base change as direct summands in degree nine. They are therefore flat and, being finitely generated and graded, free.

Induct on $|B|$, the singleton case being immediate. Suppose freeness holds for all proper subsets of $B$. Set $m=|B|-1$ and let $A_B,R_B$ be the two difference variable rings and $J_B$ the smaller ideal. Its total multiplicity is at most $12$, so $\operatorname{reg}J_B\le12$ by Derksen and Sidman \cite[Theorem~4.4]{ds}, as explained at the end of Proposition~\ref{neg:prod}. Write $U_i=\operatorname{Tor}^{R_B}_i(J_B,\mathbb Q)$. For $i>0$ it has finite length over $A_B$. Where the $x$ coordinates do not all coincide, group equal values. The remaining ideal is a tensor product of smaller ideals up to localization and free variables, hence flat over $R_B$.

Suppose there is a largest $i>0$ with $U_i\ne0$. Take a nonzero homogeneous element killed by all $x$ variables, of bidegree $(a,b)$. Low-degree freeness gives $a\ge10$. Apply the Koszul complex of $A_B$ to $U_*$. Our element gives a class in the double Koszul spectral sequence at $(m,i)$ of bidegree $(a+m,b)$. Since both indices are maximal it survives to total homology. Thus $a+b-i\le12$ and $b-i\le2$. At fixed $b$ the terms in degrees $j\ge i$ of the Koszul complex computing $U_*$ are free $A_B$-modules. Indeed they are sums of pieces of $J_B$ of $y$-degree $b-j\le2$, free by symmetry. By maximality of $i$ the $i$th term modulo boundaries has a free resolution of length at most $m-i$. Its depth at the homogeneous maximal ideal is at least $i>0$, so it has no nonzero finite length submodule, contradicting the inclusion of this $b$-component of $U_i$. Hence all positive $U_i$ vanish. In each fixed $x$-degree the module is finitely generated and graded over $R_B$. In a minimal homogeneous presentation the relation module modulo the homogeneous maximal ideal is the corresponding piece of $U_1$, hence zero. Graded Nakayama gives freeness in this degree. Taking the direct sum over $x$-degrees completes the induction.
It follows that $T_q$ has finite length over $A$ for $q>0$. It is finitely generated. Away from coincidence of all $x_i$, group them by residue field values. Conditions across groups disappear. Differences within groups can be taken as independent variables, giving the tensor product of smaller ideals with free variables adjoined, flat over $R$. Localization preserves flatness. Thus the support is confined to $x=0$.

Take the largest positive $q$ with $T_q\ne0$. For $q>1$ the table and degree-five resolution allow nonzero terms only at $a\ge10$. For $q=1$ we need only exclude $a\ge10$. In either case, if any such terms exist, there is a nonzero element among them annihilated by the homogeneous maximal ideal of $A$, of bidegree $(a,b)$ with $a\ge10$. In the double Koszul spectral sequence
\[
 \operatorname{Tor}_j^A(\mathbb Q,T_i)
           \ \Longrightarrow\
 \operatorname{Tor}_{i+j}^{A\otimes R}(\mathbb Q,\mathscr J)
\]
it gives a nonzero class at $(j,i)=(5,q)$ of bidegree $(a+5,b)$. There is no incoming higher differential and any outgoing higher differential would increase $i$. Thus it survives. The same total regularity bound $\operatorname{reg}\mathscr J\le\delta=18$ gives
\[
               a+b-q\le18,\qquad b-q\le8 .
\]

Fix $y$-degree $b$ in the Koszul complex on the $y$ variables computing $T_q$. Its $j$th term $C_j$ is a sum of copies of $\mathscr J_{b-j}$ with variables interchanged, as an $A$-module. For $j\ge q$ we have $b-j\le8$. By the table and the resolution, $C_j$ is free except possibly at $b-j=5$, when its projective dimension is one. Vanishing above $q$ gives by successive short exact sequences
\[
  \operatorname{pd}_A(C_q/\operatorname{im}\partial_{q+1})
       \le \max_{q\le j\le5,\ C_j\ne0}
              (j-q+\operatorname{pd}_A C_j)\le4 .
\]
Failure of the last inequality would require $j=5,\ q=1,\ b=10$, contrary to $b-q\le8$. Thus the cokernel has depth at least one at the homogeneous maximal ideal and cannot contain a nonzero finite length submodule. The fixed $b$-component of $T_q$ would be such a submodule. This excludes all extra terms.
\end{proof}

\subsection{Equality of intersection and product}\label{neg:product}

\begin{prop}\label{neg:prod}
In the two five-variable difference rings of the six-branch example, $\mathscr J=\mathscr P$. Thus the intersection has the stated product description despite failure of flatness over $R$.
\end{prop}
\begin{proof}
The determinant checks of Section~\ref{neg:check} and Lemma~\ref{neg:det} give $\mathscr J_a=\mathscr P_a$ for $a\le9$ with $a\ne5$. For $a=5$ the same check gives a free submodule $F\subseteq\mathscr P_5$, and we have shown that $M/F$ is generated by one class of degree nine. By symmetry the equality at $a=9$ gives $\mathscr J_{5,9}=\mathscr P_{5,9}$, placing this extra generator in $\mathscr P_5$ as well. Thus the two ideals agree at every bidegree $(a,b)$ with $\min(a,b)\le9$. By $\operatorname{reg}\mathscr J\le18$ the ideal is generated in total degrees at most eighteen, all in this range.

For this regularity bound assign every variable total degree one. The difference ideals have linear generators and $\mathscr J$ is formed by products and intersections of eighteen such factors counting multiplicities. Apply Derksen and Sidman \cite[Theorem~4.4]{ds}. Alternatively induct on total multiplicity using \cite[Corollary~3.7]{ds}. Removing one copy of edge $ij$ gives an ideal $\mathscr J'$ with $I_{ij}\mathscr J'\subseteq\mathscr J\subseteq\mathscr J'$. Together the edge ideals generate all linear variables used, and the unused ones give polynomial extensions.
\end{proof}

\section{Failure of KR-parity for the six-branch link}\label{exlink:sec}

We need only the nonfreeness of $\mathscr J_5$ in difference variables from Section~\ref{neg:rank}. No comparison theorem with affine Springer fibers is assumed. For the triply graded theory see Khovanov and Rozansky~\cite{kr}
and the description via Soergel bimodules by Khovanov~\cite{kho}.
We use the unnormalized braid degrees $(Q,A,T)$ of Gorsky and Hogancamp \cite{gh}, abbreviated GH, where $A$ is Hochschild degree and $T$ is homological degree. Write $\mathrm{HY}$ for homology with formal variables $y_i$ and $H_{\mathrm{KR}}$ for ordinary triply graded homology. Put
\[
 j=Q+T,\quad S=\mathbb Q[y_1,\ldots,y_6],\quad
 \mathfrak m=(y_1,\ldots,y_6),\quad
 \beta=\mathrm{FT}_6\,\sigma_1^2\sigma_3^2\sigma_5^2 ,
\]
where $\mathrm{FT}_6=(\sigma_1\cdots\sigma_5)^6$. A subscript $j$ indicates the direct sum over terms with $Q+T=j$.

\begin{cor}\label{exlink:main}
The closure of $\beta$ is the algebraic link of the plane curve singularity
\[
            \prod_{c=0}^2(Y-cX)(Y-cX-X^2)=0.
\]
The $S$-module $\mathrm{HY}^{A=0}_{10}(\beta)$ is not flat at $\mathfrak m$. Moreover
\[
 \dim_{\mathbb Q} H_{\mathrm{KR},10}^{A=0}(\beta)\ge253,\qquad
 H_{\mathrm{KR},9}^{A=0}(\beta)\oplus
 H_{\mathrm{KR},11}^{A=0}(\beta)\ne0 .
\]
In particular both homological parities occur in Hochschild degree zero alone.
\end{cor}

\begin{proof}
\minorhead{Closed braid presentation}
On a small sphere of radius $\epsilon$ use the argument $\theta$ of $X$ as braid parameter. With $w=Y/X$ we have
\[
 X=\epsilon e^{i\theta}(1+|w|^2)^{-1/2},\qquad
 Y=\epsilon e^{i\theta}w(1+|w|^2)^{-1/2}.
\]
The two $w$ coordinates in each pair are $c$ and $c+X$. The second point exists uniquely by the implicit function theorem for the equation for $|X|$ at $\epsilon=0$ together with $|X|\le\epsilon$. It winds once positively around $c$ in a small neighborhood. In the $Y$ coordinate the radial embedding $w\mapsto\epsilon w(1+|w|^2)^{-1/2}$ preserves these motions in three disjoint disks. The outer factor $e^{i\theta}$ rotates all points positively once. Separating the parameters of the global rotation and the internal motions, a homotopy in the parameter square makes the motions successive. Numbering points by increasing real part at $\theta=0$ gives $\beta$.

\minorhead{The image of the splitting map in height one}
In GH notation $\deg x_i=(2,0,0)$ and $\deg y_i=(-2,0,2)$, so multiplication by $y_i$ preserves $j$. Set
\[
 M=\mathrm{HY}^{A=0}_{10}(\beta),\qquad
 N=S[x_1,\ldots,x_6]_{\deg_x=5}.
\]
For now retain all six $x$ and six $y$ variables. In standard pure braid generators write $\mathrm{FT}_6=(A_{12})(A_{13}A_{23})\cdots(A_{16}\cdots A_{56})$. Appending $A_{12}A_{34}A_{56}$ gives multiplicities $s_{ik}$ equal to the contacts. Fix a splitting map $\psi:M\to N$ as in \cite[Definition~5.1]{gh} by changing one positive crossing in the two-strand full twist of each $A_{ik}$ and canceling inverse pairs. Each positive-to-negative map has tridegree zero and the target is the indicated component of the six-component unlink.

At each height-one prime $\mathfrak p$ of $S$,
\[
 \operatorname{im}\psi_{\mathfrak p}=
 \begin{cases}
 ((x_i-x_k,y_i-y_k)^{s_{ik}})_{\deg_x=5,\,\mathfrak p},
                  &\mathfrak p=(y_i-y_k),\\
 N_{\mathfrak p}, &\text{otherwise}.
 \end{cases}                                                    \tag{*}
\]
Indeed as in the proof of \cite[Proposition~5.5(3)]{gh}, tensor the splitting morphisms for distinct pure braid factors. Thus one may split all factors other than $A_{ik}$ first and finish with $A_{ik}^{s_{ik}}$. This factors a single fixed map and does not require equality of arbitrary splitting maps. By \cite[Propositions~4.3 and 4.12]{gh} the first step is invertible at $(y_i-y_k)$ as the reverse composite is a product of other $y$-differences. The remaining pure braid is conjugate to the disjoint union of a two-strand full twist raised to $s_{ik}$ and four trivial strands. The two-strand calculation \cite[Proposition~5.3]{gh} gives the image of the second step. Its ideal including exterior variables in degree $A=0$ gives the first case above. If no $y$-difference lies in $\mathfrak p$ all steps are invertible, also proving that $\psi$ is an isomorphism over the fraction field. Only the factorization from the proof of \cite[Proposition~5.5]{gh} and the two-strand calculation are used here, without any parity hypothesis.
For the full intersection description under the parity assumption,
compare Ercan~\cite[Theorem~R]{erc-as}. We use the localized maps
to test flatness in one summand.

\minorhead{From height one to the origin}
Put
\[
     D=\left(\bigcap_{i<k}(x_i-x_k,y_i-y_k)^{s_{ik}}\right)_{\deg_x=5}
                       \subset N .
\]
If $M_{\mathfrak m}$ were flat it would be free, being finitely generated by the finite rank complex below. Then $\psi_{\mathfrak m}$ would be injective and its image in the fraction field vector space would agree with the intersection of all its height-one localizations, by freeness over the normal ring $S_{\mathfrak m}$. By $(*)$ this intersection is $D_{\mathfrak m}$. Indeed the height-one conditions for $N$ first give a vector in $N_{\mathfrak m}$. Expanding with $x_i-x_k$ as one coordinate, the coefficient of its $a$th power must be divisible by $(y_i-y_k)^{\max(s_{ik}-a,0)}$, testable at the corresponding height-one prime for each edge.

In the coordinates $x_i-x_6,y_i-y_6$ for $i<6$ and $x_6,y_6$, the module $D$ splits by $x_6$-degree. The degree-zero summand is $\mathscr J_5$ in difference variables with $y_6$ adjoined. Freeness of $D_{\mathfrak m}$ would give freeness of that summand at the origin. Setting $y_6=0$ then gives freeness of $\mathscr J_5$ at the homogeneous maximal ideal of the difference variables. For a finitely generated graded module, freeness there implies global graded freeness by minimal homogeneous generators and graded Nakayama. This contradicts the six-branch computation.

\minorhead{Rank drop under specialization}
Take the $y$-ified complex of \cite[(3.1) and Definition~3.4]{gh} at $A=0$, graded by $j$. The differential raises $j$ by one and each term $C^j$ is finite free over $S$. Indeed the underlying module is the ordinary Hochschild degree-zero chain module with the $y$ variables adjoined. Ordinary $T$ is bounded and each $Q$-degree is finite-dimensional. Reduction modulo $\mathfrak m$ recovers the ordinary complex. Over the fraction field the splitting map gives the unlink homology, of dimension $\binom{10}{5}=252$ at $j=10$ and zero at odd $j$.

Let $e_j\ge0$ be the rank of $d^j:C^j\to C^{j+1}$ over the fraction field minus its rank at the origin. If $e_9=e_{10}=0$, both maps over $S_{\mathfrak m}$ have unit minors of generic rank and all larger minors vanish. Split off the image of $d^9$ and do likewise for $d^{10}$ on the quotient. This would give free homology in degree ten, a contradiction. Thus $e_9+e_{10}\ge1$. The homology dimension in degree $j$ increases by exactly $e_{j-1}+e_j$ from the generic point to the origin, giving both assertions. Finally $\beta$ has $36$ positive crossings. Both terms of each Rouquier factor have odd $Q$-degree, so $Q$ is even throughout Hochschild degree zero. Hence $j$ and $T$ have the same parity.
\end{proof}

This gives another negative answer to Question~1.33(b), recorded by
E.~Gorsky in \cite[p.~38]{k3}. Ercan~\cite[Theorems~A and P]{erc-as}
gives examples among products of full twists on initial subsets,
the class discussed in Remark~(5) there. See also
Turner~\cite[Conjecture~1.2 and Theorem~2.16]{tu}. For such products
with nonnegative exponents, the pairs of linking number at least two
form a complete graph on a subset of the strands, possibly empty.
Our three disjoint pairs preclude such a presentation up to relabeling.

\subsection{A link with both parities in each Hochschild degree}

\begin{prop}\label{exlink:all}
Let $\alpha$ be a positive product of pure braid generators $A_{ik}$ on $n\ge6$ strands, with multiplicities $m_{ik}$. Suppose six strands, after relabeling, have internal multiplicities $s_{ik}+h$, with $s_{ik}$ the contacts of Section~\ref{neg:rank} and $h\in\{0,1\}$. Set
\[
  \mathcal A_0=\{0,\ldots,n-5\},\qquad
  \mathcal A_1=\{5,\ldots,n\}.
\]
For each $a\in\mathcal A_h$ let $j_a=10-2a$. Then $\mathrm{HY}^{A=a}_{j_a}(\alpha)$ fails to be flat at the $y$ origin, and
\[
 \dim_{\mathbb Q} H_{\mathrm{KR},j_a}^{A=a}(\alpha)
       \ge \binom{n}{a}\binom{n+4}{5}+1,\qquad
 H_{\mathrm{KR},j_a-1}^{A=a}(\alpha)\oplus
 H_{\mathrm{KR},j_a+1}^{A=a}(\alpha)\ne0 .
\]
\end{prop}
\begin{proof}
Use the Hochschild cohomology convention in \cite[Definition~3.32 and Corollary~5.4]{gh}, namely $\deg\theta_i=(-2,1,0)$ (the first two signs in \cite[Definition~1.2]{gh} are opposite). In the unlink at $A=a$, $j=j_a$ still means $x$-degree five. Write $S_n=\mathbb Q[y_1,\ldots,y_n]$ and let $V$ be the $n$-dimensional span of the $\theta_i$. Retain the exterior algebra in \cite[Proposition~5.3]{gh} and intersect the height-one images as in $(*)$ to obtain
\[
 D_a=
 \left(\bigcap_{i<k}
 (x_i-x_k,y_i-y_k,\theta_i-\theta_k)^{m_{ik}}\right)_{\deg_x=5,\,\deg_\theta=a}
 \ \subseteq\
 S_n[x_1,\ldots,x_n]_{\deg_x=5}\otimes \bigwedge^a V .
\]
Indeed for each edge of multiplicity $m>0$ choose a basis of $V$ starting with $\theta_i-\theta_k$. On exterior monomials containing this first vector impose the $(m-1)$st power of $(x_i-x_k,y_i-y_k)$, and on the others the $m$th power. Edges of multiplicity zero impose no condition. Thus flatness of the relevant $y$-ified homology at the origin would imply freeness of $D_a$ there and hence globally as a graded $S_n$-module.

Label the selected indices $1,\ldots,6$ for writing the intersection. Invert all $y$-differences involving any other index. Only conditions within the six remain. Decompose $V=W\oplus U$ with $W=\langle\theta_i-\theta_6:i<6\rangle$ and $\dim U=n-5$. All remaining conditions respect the exterior degree from $W$. For $h=0$ take $\bigwedge^a U$, with the original exponent $s_{ik}$ for every edge. For $h=1$ take $\bigwedge^5 W\otimes\bigwedge^{a-5}U$. Each edge difference in exterior variables divides the top exterior component on $W$, giving the same exponents $s_{ik}$ again. The chosen exterior parts are nonzero. Taking degree zero in the additional $x$ variables gives direct summands which are copies of $D$ after scalar extension. Adjoining the new $y$ variables to $S$ and inverting the indicated differences is faithfully flat. Each residue field contains $\mathbb Q$, so new variables may take distinct values avoiding the old ones. Flatness would descend to $D$, contradicting the six-branch example.
Finally apply the rank drop argument with generic rank $\binom{n}{a}\binom{n+4}{5}$ from the unlink. The pure braid has an even crossing count, and the shifts of $Q$ in Hochschild cohomology are even by the polynomial Koszul resolution. Adjacent $j$ thus give opposite homological parities.
\end{proof}

\begin{cor}\label{exlink:ten}
For each $n\ge6$ the algebraic link $\widehat{\mathrm{FT}_n\,\sigma_1^2\sigma_3^2\sigma_5^2}$ has both homological parities in Hochschild degrees $0,\ldots,n-5$. The link of the following ten-branch plane curve has both parities in every Hochschild degree $0\le a\le10$,
\[
 \prod_{c=0}^2(Y-cX^2)(Y-cX^2-X^3)
               \prod_{d=1}^2(Y-dX)(Y-dX-X^2)=0 .
\]
\end{cor}
\begin{proof}
For the first example multiply the original curve equation by $\prod_{c=3}^{n-4}(Y-cX)$, with empty product one. The braid for the second example is
\[
     \mathrm{FT}_{10}\,\mathrm{FT}_6\,
             \sigma_1^2\sigma_3^2\sigma_5^2\sigma_7^2\sigma_9^2 .
\]
Indeed repeat the closed braid argument. After removing the outer rotation, the six $w$ coordinates near zero are $cX,cX+X^2$ with $X=r e^{i\theta}$ and $r=\epsilon(1+|w|^2)^{-1/2}=\epsilon+O(\epsilon^3)$. Replace $r$ linearly by $\epsilon$ at each point. For sufficiently small $\epsilon$ the error $O(\epsilon^3)$ is negligible compared with the common separation bound $\epsilon^2/2$. Thus the six points in this disk contribute another full twist and three internal pair twists. The other two disks contribute a two-strand twist each. On strands $1,3,7,8,9,10$ apply Proposition~\ref{exlink:all} with $h=0$, and on $1,\ldots,6$ take $h=1$. These ranges cover all degrees.
\end{proof}

\subsection{The image of the splitting map}

For the six-strand $\beta$ we strengthen $(*)$ to a global description. Here $\psi$ denotes the splitting map in Hochschild degree zero summed over $j$.
\begin{prop}\label{exlink:prod}
We have
\[
       \mathrm{HY}^{A=0}(\beta)/(\text{$S$-torsion})
                  \simeq\operatorname{im}\psi
                  =\bigcap_{i<k}(x_i-x_k,y_i-y_k)^{s_{ik}} .
\]
\end{prop}
\begin{proof}
As the map is an isomorphism over the fraction field, its kernel is precisely the torsion submodule. Apply the height-one factorization and divisibility criterion at each $j$ to obtain containment in the right side.

Conversely, by \cite[Theorem~6.16]{gh} the splitting image of $\mathrm{FT}_6$ in Hochschild degree zero contains all alternating determinants. Each extra two-strand twist supplies the corresponding $x$- or $y$-difference by \cite[Proposition~5.3]{gh}. Multiplying classes from the four factors gives a class on $\beta$ whose splitting image is the product. Indeed Hochschild degree zero consists of elements with equal left and right polynomial actions, equivalently bimodule maps from the unit. Take such $y$-cycle representatives for pure braids. Tensoring over the polynomial ring still gives elements with equal left and right actions. Identify the $y$ variables by strand across the complexes. The tensor differential satisfies the graded Leibniz rule, giving a cycle whose class is unaffected by changes by boundaries. The chosen splitting map is the tensor product of those on the factors and sends this class to the ordinary product. Polynomial multiples are allowed throughout.

In the determinant columns replace $x_i,y_i$ by $x_i-x_6,y_i-y_6$. Expansion still gives polynomial combinations of the original alternating determinants. By Proposition~\ref{neg:prod} these products generate the entire intersection after adjoining the common variables $x_6,y_6$ to the difference ring. This proves equality. The product formula alone does not establish torsion-freeness of the source.
\end{proof}

\section{Injectivity and the odd generator for six strands}\label{ekr:sec}

Retain the GH degrees of Section~\ref{exlink:sec}. Put
\[
 P=\mathbb Q[x_1,\ldots,x_6],\quad S=\mathbb Q[y_1,\ldots,y_6],
 \qquad
 \beta_m=\mathrm{FT}_6\prod_{a=1}^m\sigma_{2a-1}^2,\quad 0\le m\le3.
\]
In this section write $D_m$ for the intersection ideal in $P\otimes S$ with each edge taken once and the first $m$ disjoint pairs taken once more. Thus $D_3$ is the right side of Proposition~\ref{exlink:prod}. All Hom spaces below are in Hochschild degree zero, ordinary bimodule maps and their complexes.

\begin{thm}\label{ekr:main}
For $0\le m\le3$ the splitting map induces a triply graded isomorphism
\[
                       \mathrm{HY}^{A=0}(\beta_m)\ \simeq\ D_m.
\]
For $\beta=\beta_3$ the ordinary triply graded homology in Hochschild degree zero is $D_3/(y_1,\ldots,y_6)D_3$ in even $T$ and in odd $T$ it is
\[
        \mathbb Q[x_6]\cdot z,\qquad
        (Q,T)(z)=(-10,19),\qquad x_i z=x_6z\quad(1\le i\le6).
\]
Hence in the grading $j=Q+T$ of Section~\ref{exlink:sec},
\[
      \sum_j q^j\dim H_{\mathrm{KR},j}^{A=0}(\beta)
          =\frac1{(1-q^2)^6}+\frac{q^9}{1-q}.
\]
\end{thm}

\subsection{The two intermediate ideals}

For $m=1,2$ the ideal $D_m$ is again the ideal of six-row alternating determinants times the difference ideals of the first $m$ pairs. We specify all changes needed to check this. In the lower bound calculation of Section~\ref{neg:check} keep the same prime, evaluation, columns and order. Select $E$ only among the first $m$ pairs and replace $3-|E|$ by $m-|E|$. In \texttt{lower.py}, within \texttt{seeds} change \texttt{range(8)} to \texttt{range(1<<pairs)} and \texttt{b+3-t} to \texttt{b+pairs-t}. In \texttt{check} change \texttt{range(10)} to \texttt{range(9)} and use expected degree
\[
       (15+m)\binom{a+3}{3}+m\binom{a+2}{3}
\]
removing \texttt{+int(d==5)} from the assertion. Use the global constant \texttt{pairs} for $m$, first one and then two, to avoid the internal monomial variable name.

The command \texttt{python3 intermediate.py} makes these changes and computes both rows. All ranks are full and the degree sums are
\[
\begin{array}{c|rrrrrrrrr}
 a&0&1&2&3&4&5&6&7&8\\\hline
 m=1&16&65&164&330&580&931&1400&2004&2760\\
 m=2&17&70&178&360&635&1022&1540&2208&3045
\end{array}
\]
The proof of Lemma~\ref{neg:det} gives equality for $x$-degrees up to eight. Interchanging variables and applying the regularity bound $15+m\le17$ of Proposition~\ref{neg:prod} gives equality in all degrees. Adjoin the two common variables again. Thus the image calculation of Proposition~\ref{exlink:prod} applies to both intermediate braids. For $m=0$ the isomorphism follows from \cite[Theorem~6.16]{gh}. We must prove injectivity at each step.

\subsection{Two Hom spaces when two parameters coincide}

Assume $0\le m<3$ and $\mathrm{HY}^{A=0}(\beta_m)\simeq D_m$. Set $i=2m+1$, $s=(i,i+1)$ and
\[
              x=(x_i-x_{i+1})/2,\qquad
              \alpha=y_i-y_{i+1},\qquad S'=S/(\alpha).
\]
The invariants $P^s$ for the transposition give $P=P^s\oplus xP^s$. Over $S'$ take $C=\mathrm{FY}(\beta_m)\bmod\alpha$. Write $B=P\otimes_{P^s}P$ without the usual internal shift for now, and $1$ for the unit bimodule $P$. Scalar extension to $S'$ is implicit.
To specify the category after specialization, take the pure braid objects of \cite[Section~2]{gh} and those with permutation $s$, specialize to $S'$ and forget the permutation labels. They become curved bimodule complexes with curvature $\sum_k (x_k^{\rm left}-x_k^{\rm right})y_k$. Use all $S'$-linear bimodule maps and the ordinary Hom differential. Its square vanishes since the curvatures agree. Tensor products no longer permute coefficients and the two intermediate curvature terms cancel, identifying ordinary and GH tensor products. Existing homotopy equivalences persist, in particular invertibility of $C$. Take zero differential on $B$ since the curvature vanishes there.

Put
\[
 H=H^*\operatorname{Hom}(1,C),\qquad
 K=H^*\operatorname{Hom}(B,C).
\]
With source $1$ or $B$, chain-level Hom consists of elements of $C$ on which the left and right actions of $P$ or $P^s$, respectively, agree. A map is specified by the image of $1$ or $1\otimes1$. The curvature vanishes on both subspaces. Over $S$ the chain terms of $\operatorname{Hom}(1,-)$ are obtained by adjoining formal variables to ordinary chain groups, and $\alpha$ acts without torsion on $D_m$. The long exact sequence for reduction modulo $\alpha$ gives
\[
                              H=D_m/\alpha D_m.
\]
In particular $H$ has only even $T$. The action of $s$ on $H$ comes from simultaneous transposition of both sets of original variables. The following sign is crucial,
\begin{equation}\label{ekr:sign}
                        h\in H,\ xh=0\quad\Longrightarrow\quad sh=-h .
\end{equation}
Indeed for a representative $f\in D_m$ one has $xf\in\alpha D_m$, whence $f=\alpha g$ in the polynomial ring. The other edge power conditions still hold for $g$, since their primary ideals have radicals excluding $\alpha$. The newly selected edge has multiplicity one and $g-sg$ vanishes when the two points coincide. Thus $g-sg\in D_m$, proving \eqref{ekr:sign} as $s\alpha=-\alpha$.

Left and right multiplication by $x$ agree on $K$. The bimodule homotopy moving $x$ along a pure braid restricts to $P^s$-central elements. Use the dot sliding homotopy in the proof of \cite[Proposition~3.27]{gh} or apply $\tfrac12(\partial_{y_i}-\partial_{y_{i+1}})$ to the curvature identity for the pure braid before specialization. Use the maps
\[
        I:H\longrightarrow K,\quad h\longmapsto h,\qquad
        N:K\longrightarrow H,\quad u\longmapsto xu+ux .
\]
The latter has $P$-central image since $x^2\in P^s$. Then $IN=2x$ and $NI=2x$, and both maps commute with $x$.

\subsection{Identities from a positive crossing}

\begin{lem}\label{ekr:norm}
There exists a rational linear operator $\partial:K\to K$ with
\[
           \partial x+x\partial=1,\qquad
                          N\partial I=1+s .
\]
In particular $N$ is injective.
\end{lem}

\begin{proof}
\minorhead{A morphism of triangles}
Let $b:B\to1$ be multiplication. At $\alpha=0$ the positive crossing is $F=[B(1)\xrightarrow{b}1(1)]$ in $T=0,1$. Temporarily suppress the common internal shift. There is a homotopy equivalence $FC\simeq CF$ since the full twist is central and the previous pairs are disjoint from this crossing. Juxtaposition denotes tensor over $P$. We can choose a homogeneous closed morphism
\[
                 A:BC\longrightarrow CB,\qquad
                   (1_C b)A\simeq b1_C .
\]
Indeed in the cone triangle of $CB\to C$ the obstruction to lifting $b1_C$ belongs to $H^1\operatorname{Hom}(BC,CF)$ with the two columns of $CF$ in degrees $0,1$. By $CF\simeq FC$ and cancellation of the invertible object $C$, this group is $H^1\operatorname{Hom}(B,F)$ with the internal grading adjusted for shifts. It vanishes because $\operatorname{Hom}(B,B)\to\operatorname{Hom}(B,1)$ is surjective (any map $B\to1$ is a polynomial multiple of multiplication) and formal variables have $T$-degree two, with no negative degrees to contribute. Put the homotopy in the off-diagonal position to obtain a closed morphism
\[
       \widetilde\tau: FC\longrightarrow CF
\]
with $A$ on the $B$ column, identity on the $1$ column and the only possible off-diagonal entry from $B$ to $1$. Explicitly, multiply the coordinate of $C^j$ in the $1$ column of $CF$ by $(-1)^j$. Both differentials become lower triangular with lower right entry $-d_C$ and the inserted homotopy $H_0$ satisfies $(1_C b)A-b1_C=d_CH_0+H_0d_{BC}$.

For a $P^s$-central element $u$, write uniquely
\[
             A(1\otimes u)=D(u)\otimes1+\partial(u)\otimes x
                  \quad\text{in } CB=C\otimes_{P^s}P .
\]
Both coefficients are again $P^s$-central and define chain maps. Multiplication on the right by $x$ gives $\partial(ux)=D(u)$. Restricting the lifting homotopy to these central elements gives $D(u)+\partial(u)x=u$ in homology, the first identity.

\minorhead{Computing conjugation}
Take the negative crossing $G=[1(-1)\xrightarrow{b^*}B(1)]$ in $T=-1,0$ with $b^*(1)=x\otimes1+1\otimes x$. On the middle term $BB\oplus1$ of $FG$ take
\[
 \begin{split}
 \iota:1\to FG,\qquad
     &1\longmapsto(x\otimes1\otimes1+1\otimes1\otimes x,1),\\
 \pi:FG\to1,\qquad
     &(a\otimes f\otimes c,r)\longmapsto r-a\,\delta(f)c,
       \qquad \delta(f_0+xf_1)=f_1\quad(f_0,f_1\in P^s).
 \end{split}
\]
Set both maps to zero on the other terms. They are inverse homotopy equivalences. Indeed the incoming and outgoing maps at the middle term are $(1_B b^*,b)^{\mathsf t}$ and $(b1_B,-b^*)$. Thus both maps are chain maps and $\pi\iota=1$. Now use $FG\simeq1$ and the fact that the degree-zero endomorphisms of the unit are scalars.

For $h\in H$ consider the conjugation defined by $\widetilde\tau$,
\[
        1\xrightarrow{\iota}FG
         \xrightarrow{1_F h 1_G} FCG
         \xrightarrow{\widetilde\tau 1_G} CFG
         \xrightarrow{1_C\pi} C .
\]
Since $h$ has even $T$-degree, the definition of $\pi$ gives contribution $h$ from the $1$ column, $-x\partial(Ih)-\partial(Ih)x$ from the $B$ column and zero from the off-diagonal entry. Thus conjugation is $1-N\partial I$.

On the other hand this operator is a scalar multiple of $s$. First work with all $y$ variables. Move the crossing through the full twist using the normalized commutation isomorphism of \cite[Theorem~6.5 and Lemma~6.7]{gh}. Commute it past other factors on disjoint strands. Since the splitting map is a tensor product of the individual ones, conjugation on the splitting image interchanges the two sets of strand coordinates. Indeed use \cite[(6.6)]{gh} on the full twist. The other splitting morphisms commute directly with the crossing, leaving conjugation on polynomials by the crossing. By induction the splitting map is injective. The equivariance on $D_m$ thus holds before reduction. It descends to $H=D_m/\alpha D_m$ since $s\alpha=-\alpha$ and multiplication by $\alpha$ on the original homology is injective. This argument takes the quotient of $D_m$ itself. The map from that quotient to $(P\otimes S)/(\alpha)$ can have a kernel, as the class of $\Delta_m$ below illustrates. We may replace the inverse isomorphisms canceling the positive and negative crossings by $\iota,\pi$, since the scalars cancel. Now $FC$ and $CF$ are isomorphic invertible objects, so maps of internal and homological degree zero between them modulo homotopy form a space of dimension at most one. Cancel the invertible objects and compute endomorphisms of the unit. Thus $\widetilde\tau$ induces some scalar multiple of $s$, possibly zero so far.

\minorhead{Determining the scalar}
Write $\Delta_m$ for the product of $y$-differences with multiplicities from $D_m$ and let $h$ be its class in $H$. This is nonzero since $\Delta_m/\alpha$ fails the selected edge condition, and $sh=-h$. We prove $Ih=0$. Cyclically permute the pure braid factors of the full twist to place $A_{i,i+1}=\sigma_i^2$ last. Commute it with the disjoint extra factors, making it the final factor of the braid. The cyclic permutation preserves the full twist by centrality. The associated splitting maps of the full twist differ only by a nonzero scalar, by the degree-zero part of \cite[Proposition~6.1]{gh}. On all other factors use reverse splitting maps. On the final factor use the inclusion of the rightmost column of the two-strand model
\[
 B_i(-1)\ \rightleftarrows\ B_i(1)\ \longrightarrow\ 1(2)
\]
where $B_i=B(1)$ is the shifted Soergel bimodule, with arrows as in \cite[Section~5.1]{gh}. Splitting multiplies by $\alpha$ on the rightmost column and the forward and reverse composites on all other factors give the corresponding $y$-differences. Their product represents a nonzero scalar multiple of $h$. On bimodule maps $I$ is precomposition with $b:B\to1$, which may be performed on the final factor alone. Modulo $\alpha$ the backward differential vanishes and the incoming arrow to the rightmost column is the shifted $b$, so this composite is a boundary. Thus $Ih=0$. It follows that $1-N\partial I$ fixes $h$ and the scalar is $-1$, proving the second identity.

\minorhead{Injectivity}
If $Nu=0$ then $xu=0$ and $u=x\partial u$ by the first identity. Set $g=N\partial u$. Then $xg=Nu=0$, so \eqref{ekr:sign} and the second identity give
\[
             0=(1+s)g=N\partial I g
                        =2N\partial(x\partial u)=2g .
\]
Hence $2u=2x\partial u=Ig=0$.
\end{proof}

\subsection{Adding a full twist and specializing the parameters to zero}

\begin{proof}[Proof of Theorem~\ref{ekr:main}]
Return to the full parameter ring $S$. Put $\widetilde C=\mathrm{FY}(\beta_m)$ and $E=\mathrm{FY}(\sigma_i^2)$. In the two-strand model of \cite[Section~5.1]{gh} fix the following signs, writing $x_L,x_R$ for the two actions of $x=(x_i-x_{i+1})/2$. The forward arrows are
\[
 B_i(-1)\xrightarrow{x_R-x_L} B_i(1)\xrightarrow{b}1(2),
\]
and the reverse arrow from the middle to the first column is $-\alpha$ times the identity. The square of the differential on each $B$ column is $(x_L-x_R)\alpha$, as required by the curvature. The rightmost column $1(2)$ in $T=2$ is a subobject. Tensor on the left by $\widetilde C$ and apply $\operatorname{Hom}(1,-)$. This gives a short exact sequence of complexes by termwise splitting. The subcomplex has homology a shift of $D_m$.

Projection from the quotient complex to the first column followed by reduction modulo $\alpha$ is a quasi-isomorphism. Up to shifts the two columns have the same free $S$-module of chains and the backward arrow is multiplication by the nonzerodivisor $\pm\alpha$. For a cycle in the kernel with first coordinate $\alpha u$, subtract the boundary of $u$ in the second column with suitable sign. The first coordinate becomes zero. Injectivity of the backward arrow then forces the second coordinate to vanish. The projection is termwise surjective. Thus the quotient has homology $H^*\operatorname{Hom}(1,CB)$ up to shift, identified with $K$ by the chain-level isomorphism
\[
      u\ \longmapsto\ xu\otimes1+u\otimes x .
\]
Expand in $1,x$ in $C\otimes_{P^s}P$. Commuting with $x$ forces the first coefficient to be the second multiplied on the left by $x$. Commuting with $P^s$ says both coefficients are $P^s$-central.

Now split the final two-strand full twist to map to $\widetilde C$. The splitting of \cite[Section~5.1]{gh} has components $(b,0,\alpha)$ in this convention. It is closed since the composite on the middle column is $-\alpha b+\alpha b=0$. Thus reduction modulo $\alpha$ after the induced homology map is projection to quotient homology followed by $N:K\to H$. Indeed multiplication $b$ gives $ux+xu$ under the displayed isomorphism. As $N$ is injective, any class sent to zero comes from the subcomplex. On its homology the composite with splitting is multiplication by $\alpha$, injective on $D_m$. Thus the last splitting is injective. Split $\beta_m$ by induction and combine with the image calculation at the beginning of this section to obtain the assertion for $\beta_{m+1}$. This finishes the induction through $m=3$.

Finally take the Hochschild degree-zero $y$-ified complex of $\beta_3$ and use the Koszul complex on $y_1,\ldots,y_6$ to specialize all parameters to zero. The terms are free over $S$ and the Koszul direction has only six steps, so total homology is $H_{\mathrm{KR}}^{A=0}(\beta_3)$. With $p$ Koszul factors the two cochain indices are $T_C+2p$ and $-p$, where $T_C$ includes the parameter degrees. The second index lies in $[-6,0]$, so both filtrations are finite in each total degree. Taking homology in the other direction first gives the second page $\operatorname{Tor}^S_p(D_3,\mathbb Q)$. Assign $(Q,T)=(-2,1)$ to each exterior generator so that the total differential has degree $(0,1)$. For ordinary polynomial bidegrees $(a,b)$ on Tor, including exterior degree in $b$, the actual degrees are
\[
                         (Q,T)=(2a-2b,\,2b-p).
\]
By Theorem~\ref{neg:Tor} after adjoining $x_6,y_6$ the positive Tor groups consist of one $\mathbb Q[x_6]$ in $p=1$, with generator of degree $(a,b)=(5,10)$ killed by all $x_i-x_6$. No differentials follow the second page. The columns have opposite $T$-parities, so there is no extension problem as graded $P$-modules. Substitution gives the two descriptions.

For the series formula, fix total $x$-degree $d$. Inverting all $y$-differences shows that this component of $D_3$ has $S$-rank $\binom{d+5}{5}$. Its minimal graded free resolution has at most two terms, with one generator at the first step for $d\ge5$ and none otherwise. Step zero therefore has $\binom{d+5}{5}+\mathbf1_{\{d\ge5\}}$ generators, contributing at $j=2d$. The class of step one contributes at $j=2d-1$. The extra terms sum to $(q^9+q^{10})/(1-q^2)=q^9/(1-q)$.
\end{proof}

\section{Unreduced gradings and two coefficient comparisons}\label{os:dict}

Let the $n$ smooth branches of the plane curve germ $C$ be $Y=\lambda_i(X)$. The argument of $X$ gives an oriented pure braid $\beta$ with closure $K_C$. Its writhe $e$ is twice the sum of pairwise linking numbers, which are winding numbers of $\lambda_i-\lambda_j$. Thus
\[
              e=2\sum_{i<j}s_{ij}=2\delta,\qquad
                    \mu-1=2\delta-n=e-n .
\]
Let $P_\beta(Q,A,T)$ be the dimension series of \emph{ordinary} unnormalized KR homology in the conventions of Section~\ref{exlink:sec},
\[
     P_\beta(Q,A,T)=\sum_{i,r,k} h_{i,r,k}\,Q^i A^r T^k ,
        \qquad \dim H_{\mathrm{KR},j}^{A=r}(\beta)
                    =\sum_{i+k=j} h_{i,r,k}.
\]

We use the substitution in Kivinen and Trinh \cite[Appendix~A.3, part (1) and (A.3)]{kt}. Their unreduced series $\overline{\mathrm{hhh}}_\beta(A,Q,T)$ is $P_\beta(Q,A,T)$ of \cite[Section~1.6]{gh}. Both take Hochschild cohomology first and then Rouquier complex homology. Extending scalars from $\mathbb Q$ to $\mathbb C$ leaves graded dimensions unchanged. Thus
\begin{equation}\label{os:substitute}
 \overline{\mathcal P}_{K_C,\mathrm{ORS}}(a,q,t)
       =a^{e-n}q^n t^e\,P_\beta(q,a^2q^2t,t^{-1}).
\end{equation}
We use the corrections of \cite[Remarks~A.1 and A.2]{kt}, including the prefactor in the unreduced series. For example the trivial one-strand braid series $(1+AQ^{-2})/(1-Q^2)$ becomes $(a^{-1}+at)/(q^{-1}-q)$ as in \cite[Example~A.3]{kt}.

After multiplying by $(q/a)^{\mu-1}$, \eqref{os:substitute} gives termwise
\begin{equation}\label{os:degrees}
              Q^i A^r T^k \longmapsto
              a^{2r}q^{e+i+2r}t^{e+r-k}
              \quad\text{in }\mathcal P_C.
\end{equation}
At fixed Hochschild degree $r$, raising $T$-degree by one lowers $t$-degree by one. As $e$ is even the normalized $t$-degree has the parity of $r-k$. On the geometric side, \cite[Conjecture~2]{ors} assigns sign $(-1)^{i+w}$ to weight $w$ in compactly supported cohomology of degree $i$, precisely our convention for $W(-;t)$ in \eqref{os:ors}.

\minorhead{Collecting terms by $Q+T$}
At $t=q^{-1}$ equation~\eqref{os:degrees} gives
\begin{equation}\label{os:krdiag}
 [a^{2r}]\mathcal P_C(a,q,q^{-1})
      = q^r\sum_j q^j\,\dim H_{\mathrm{KR},j}^{A=r}(\beta).
\end{equation}
Specialization is well-defined termwise on the link side since $k$ is bounded and $i$ bounded below. No summation convention is needed on the geometric side either. Write $\widetilde B=O^n$ for the normalization. Each ideal has projections $X^{b_i}O$ in $\widetilde B$ and contains $\bigoplus_i X^{b_i+\sum_{j\ne i}s_{ij}}O$ by the conductor. Fixing projection exponents embeds the parameter space into a Grassmannian with ambient dimension depending only on $\delta$. Each colength involves finitely many exponents. Apply this separately to both members of a nested pair. Thus all weight polynomials have uniformly bounded degrees.

\begin{cor}\label{os:krfail}
Equation~\eqref{os:ors} fails for the six-branch curve of Corollary~\ref{exlink:main}. For $r=0,1$,
\[
 \begin{aligned}
   {[a^{2r}q^{10-r}]}\mathcal P_C(a,q,q^{-1})&\ge 252\binom6r+1,\\
   {[a^{2r}q^{10-r}]}\mathcal W_C(a,q,q^{-1})&=252\binom6r .
 \end{aligned}
\]
In the adjacent degrees $9-r$ and $11-r$ in $q$ both geometric coefficients vanish while at least one link coefficient is positive.
\end{cor}
\begin{proof}
By Theorem~\ref{os:special}, $[a^{2r}]\mathcal W_C(a,q,q^{-1})=q^{-r}\binom nr(1-q^2)^{-n}$. For $n=6$ the coefficient of $q^{10-r}$ is $\binom6r\binom{10}5$ and the adjacent coefficients vanish. In these three degrees \eqref{os:krdiag} uses homology in $j=10-2r$ and $j=10-2r\pm1$. Apply Proposition~\ref{exlink:all}.
\end{proof}

For the two families in Corollary~\ref{exlink:ten}, replace $252\binom6r$ by $\binom{n+4}{5}\binom nr$ in the respective ranges $0\le r\le n-5$ and $0\le r\le10$. In particular the ten-branch curve gives an inequality in every Hochschild degree. More generally on split curves as here, \eqref{os:ors} would force all homology of odd $j$ to vanish by \eqref{os:krdiag} and Theorem~\ref{os:special}. For a pure braid all $Q$-degrees are even, so all homological degrees $T$ would have to be even as well.

\minorhead{Odd weights before specialization}
We can also read a necessary condition in the separate gradings. Here $e=36$. By Corollary~\ref{exlink:main} there are $j\in\{9,11\}$ and odd $k$ with $h_{j-k,0,k}>0$. Both terms of the positive crossing complex are in $T=0,1$ by \cite[(2.1a) and Example~3.7]{gh}. Thus $1\le k\le35$. Set
\[
                    l=(36+j-k)/2 .
\]
Equation~\eqref{os:degrees} gives
\[
        [a^0 q^{2l}t^{2l-j}]\mathcal P_C(a,q,t)>0,
       \qquad
       \begin{cases}
         5\le l\le22,& j=9,\\
         6\le l\le23,& j=11.
       \end{cases}
\]
In the original unreduced series this is the coefficient of $a^{30}q^{2l-30}t^{2l-j}$. The geometric part at $a^0$ uses only ordinary Hilbert schemes. Thus vanishing of the corresponding odd weight coefficients $[t^{2l-j}]W(\mathcal H^{l,0};t)$ in both ranges would independently rule out \eqref{os:ors}. The specialization above does not need these individual coefficients. After Corollary~\ref{os:exactdiff} we isolate the offending terms explicitly.

\subsection{An independent test of the KhR versus Quot formula}\label{os:kt4}

Retain the split curve and pure braid of Section~\ref{os:dict}. Here $a,q,t$ are the KT variables. Let $Q_{l,r}^{\rm nest}$ parametrize stable lattices $M$ in the normalization $\widetilde B$ with stable sublattices $N$ satisfying
\[
              \dim \widetilde B/M=l,\qquad
              XM+YM\subseteq N\subseteq M,\qquad \dim M/N=r .
\]
By \cite[Conjecture~4 and Corollary~3.5]{kt}, the proposed identity is
\begin{equation}\label{os:kt4eq}
     \overline{\mathsf X}_\beta(a,q,t^2)
        \ \stackrel{?}{=}\ \Psi(a,F_{\rm Quot}(q,t))
        = \sum_{l,r} q^l a^r t^{r(r-1)}
                    \chi_{\rm KT}(Q_{l,r}^{\rm nest},t).
\end{equation}
With the convention of Section~\ref{os:question}, $\chi_{\rm KT}(U,t)=W(U;-t)$. For the fixed point test we put $t=1$ and verify that changing the sign of the weight variable has no effect there.

\begin{cor}\label{os:kt4fail}
Equation~\eqref{os:kt4eq} fails for the six-branch example of Corollary~\ref{exlink:main}. At $t=1$ the coefficient of $a^0 q^5$ on the left is at least $253$, whereas on the right it is exactly $252$. For the two families of Corollary~\ref{exlink:ten}, in the respective ranges $0\le r\le n-5$ and $0\le r\le10$, the coefficient of $a^r q^5$ on the left strictly exceeds that on the right.
\end{cor}

\begin{proof}
By the two grading substitutions in \cite[Appendices~A.3 and~A.4]{kt},
\[
 \overline{\mathsf X}_\beta(a,q,t^2)
      =t^e P_\beta(q^{1/2},aq,q^{1/2}t^{-1}).
\]
Thus at $t=1$ the coefficient of $a^r q^5$ on the left is $\dim H_{\mathrm{KR},10-2r}^{A=r}(\beta)$. By Proposition~\ref{exlink:all} this is at least $\binom nr\binom{n+4}5+1$. Moreover at least one coefficient at $a^r q^{9/2}$ or $a^r q^{11/2}$ is positive.

Count fixed points of the coordinate torus on the geometric side. To justify the weight specialization, take an equivariant projective embedding of a finite truncation. Stratify by the index set of nonzero homogeneous eigenvector coordinates. On any nonfixed stratum $U$ two nonzero coordinates have distinct weights. Their ratio is an invertible semi-invariant function $g$. Choose a one-parameter subgroup for which $g$ has weight $d>0$. The action map
\[
                 \mathbb G_m\times g^{-1}(1)\longrightarrow U
\]
is the pullback along $g$ of the $d$th power map, hence a $\mu_d$-torsor. With rational coefficients compactly supported cohomology of $U$ is the $\mu_d$-invariant part of the cohomology with compact support of the cover. Translation by $\mu_d$ on $\mathbb G_m$ acts trivially on this cohomology of $\mathbb G_m$. Thus K\"unneth gives a common factor $t^2-1$ and the strata contribute zero at $t=\pm1$.

The fixed lattices are exactly $M=\bigoplus_i X^{b_i}O$ with $b_i\ge0$ and $\sum b_i=l$. Here $YM\subseteq XM$ and fixed $N$ correspond precisely to raising $r$ exponents by one. The geometric side at $t=1$ is therefore
\[
    \sum_{l,r} q^l a^r\binom{l+n-1}{n-1}\binom nr
                      =\frac{(1+a)^n}{(1-q)^n}.
\]
The coefficient of $a^r q^5$ is exactly $\binom nr\binom{n+4}5$, and no half-integral noninteger powers of $q$ occur.
\end{proof}

This test compares ordinary KR homology directly with the Quot virtual weight series, without using any Hilb versus Quot conjecture. For homology with parameters, the order of taking homology and setting $y=0$ requires separate analysis. The coefficient test addresses only \cite[Conjecture~4]{kt}.

\subsection{Exact discrepancy in the lowest exterior degree}\label{os:exact}

\begin{cor}\label{os:exactdiff}
For the six-branch curve of Corollary~\ref{exlink:main}, the normalized series in degree $a^0$ satisfy
\[
 \boxed{\quad
 [a^0]\bigl(\mathcal P_C(a,q,q^{-1})-\mathcal W_C(a,q,q^{-1})\bigr)
                            =\frac{q^9}{1-q}\quad}.
\]
Before specialization the odd $t$-degree part of $[a^0]\mathcal P_C(a,q,t)$ is $q^{26}t^{17}/(1-q^2)$, corresponding to $a^{30}q^{-4}t^{17}/(1-q^2)$ in the original unreduced series.
\end{cor}

\begin{proof}
By Theorem~\ref{ekr:main} ordinary KR homology in Hochschild degree zero and odd $T$ consists of the generator $z$ in $(Q,T)=(-10,19)$ and its multiples by powers of $x_6$. For $e=36$, $r=0$, equation~\eqref{os:degrees} gives $q^{26+2h}t^{17}$ once for each $h\ge0$.

In even $T$ use $D_3,S$ from Theorem~\ref{ekr:main}. At fixed $x$-degree $d$ write $(D_3)_d$ for the corresponding $S$-module. Inverting all $y$-differences turns the intersection into the whole ring, so the rank is $\binom{d+5}5$. By the Tor calculation there only zeroth and first Tor can be nonzero. First Tor has dimension one for each $d\ge5$ and vanishes otherwise. Alternating ranks in a finite free resolution give
\[
     \dim_{\mathbb Q}\bigl(D_3/(y_1,\ldots,y_6)D_3\bigr)_d
                         =\binom{d+5}5+\mathbf 1_{\{d\ge5\}}.
\]
This part has $j=Q+T=2d$. Combining with odd $T$ in \eqref{os:krdiag} yields
\[
 [a^0]\mathcal P_C(a,q,q^{-1})
        =\frac{1}{(1-q^2)^6}
          +\frac{q^{10}}{1-q^2}+\frac{q^9}{1-q^2}.
\]
Subtract the first term by Theorem~\ref{os:special} to conclude.
\end{proof}

Similarly at $a^0$ and $t=1$, the left side of \eqref{os:kt4eq} minus the right side equals
\[
              \frac{q^5+q^{9/2}}{1-q}
                       =\frac{q^{9/2}}{1-q^{1/2}} .
\]
Here the exponent of $q$ is $j/2$. The half-integral degree test
also appears in \cite[Corollary~5.3]{erc-as} and
\cite[Corollary~1.3]{su}. For our link the class at $j=9$ alone
detects failure before specialization. Write $u=q^{1/2}$. The class in
$(Q,A,T)=(-10,0,19)$ contributes $a^0u^9t^{17}$ to the left side of
\eqref{os:kt4eq}. The series $F_{\rm Quot}$ has only even powers of $u$,
and $\Psi$ preserves this property.

For~\eqref{os:ors} we apply the multiplicity test of
\cite[p.~12]{erc-as}. For every
$b\ge0$ the coefficient of $a^0q^{26+2b}t^{17}$ on the link side is one.
Each rational pure Hodge structure
$\operatorname{Gr}_{17}^W H_c^i(\mathcal H^{13+b,0};\mathbb Q)$
has even dimension, since complex conjugation pairs types $(p,q)$ and
$(q,p)$ with $p+q=17$. The geometric coefficient is therefore even.
Appendix~\ref{app:lean} gives the stronger value zero.

\section{Splitting and a product formula in every Hochschild degree}\label{eka:sec}

Let $n\ge2$, $k\ge1$, $P=\mathbb Q[x_1,\ldots,x_n]$ and $S=\mathbb Q[y_1,\ldots,y_n]$. Put
\[
  \mathcal E=P\otimes S\otimes\bigwedge(\theta_1,\ldots,\theta_n),
 \qquad
 J_k=\bigcap_{i<j}(x_i-x_j,y_i-y_j,\theta_i-\theta_j)^k
                  \subset\mathcal E .
\]
The exterior variables still have degree $(-2,1,0)$. Write $I_e=(x_i-x_j,y_i-y_j)$ for $e=\{i,j\}$, \emph{excluding} the exterior difference. Let $L$ consist of $r$ disjoint adjacent pairs $e=\{i,i+1\}$, with arbitrary positive integers $p_e$. Put
\[
         \beta(L)=\mathrm{FT}_n^k\prod_{e=\{i,i+1\}\in L}\sigma_i^{2p_e},
             \qquad
           D(L)=J_k\prod_{e\in L} I_e^{p_e}.
\]

For $L=\varnothing$ the full-twist calculation is
\cite[Theorem~6.16]{gh}. For three strands and one additional
pair, compare Turner's polynomial product formula in
\cite[Theorem~1.14 and Section~6]{turner}.

\begin{thm}\label{eka:main}
In all Hochschild degrees the splitting map induces an isomorphism
\[
                 \mathrm{HY}(\beta(L))\ \simeq\ D(L)
\]
of triply graded $\mathcal E$-modules. Moreover $\operatorname{pd}_S D(L)\le r$. In particular this computes $y$-ified homology in all Hochschild degrees simultaneously for the six-strand example with three extra full twists. The description uses a product and requires no general equality with the corresponding intersection.
\end{thm}

\subsection{A polynomial module lemma}

We also consider the expression $D(L)$ for matchings without an adjacency requirement. Whenever two unused indices $i,j$ exist, set $s=(i,j)$, $x=(x_i-x_j)/2$, $\alpha=y_i-y_j$. Let $s$ act simultaneously on the three sets of coordinates. Write
\[
        D=D(L),\qquad D_p=(x,\alpha)^pD,\qquad
        H_p=D_p/\alpha D_p,\qquad \lambda_p=(-1)^{k+p}\quad(p\ge0).
\]
Superscripts $\pm1$ denote eigenspaces of $s$. Projective dimension bounds may be read at each fixed $x$-degree and exterior degree, where the components are finitely generated over $S$.

\begin{lem}\label{eka:algebra}
For every matching $L$ we have $\operatorname{pd}_S D(L)\le |L|$. For any additional disjoint pair and each $p\ge0$,
\[
    \ker(x^2:H_p\to H_p)=\ker x,\qquad
    \ker(x:H_p\to H_p)\subset H_p^{\lambda_p},\qquad
                 xH_p^{\lambda_p}=H_p^{-\lambda_p}.
\]
In particular
\[
              xH_p= H_p^{-\lambda_p}\ \oplus\
                                      x H_p^{-\lambda_p}.
\]
\end{lem}

\begin{proof}
\minorhead{Eigenvalues of generators}
By \cite[Lemma~7.5 and Proposition~7.7]{gh}, $J_k$ has generators over $P\otimes S$ transforming by $\operatorname{sgn}^k$ under simultaneous permutations of the three sets of variables. The results are stated over $\mathbb C$ but generation descends by faithful flatness since the eigenspaces are defined by rational averaging idempotents. Specifically $J_k$ is generated by products of one alternating superpolynomial and $k-1$ ordinary alternating polynomials, with no $\theta$ variables needed in the coefficients. Thus $D_p$ has generators of eigenvalue $\lambda_p$ over $P\otimes S$. Modulo $\alpha$ every anti-invariant coefficient is $x$ times an invariant. This gives $xH_p^{\lambda_p}=H_p^{-\lambda_p}$. Once $\ker x\subset H_p^{\lambda_p}$, multiplication by $x$ identifies $H_p^{-\lambda_p}$ with the second summand of the stated direct sum up to a grading shift.

\minorhead{No previous pairs}
For empty $L$, $D=J_k$ is free over $S$ by \cite[Theorems~6.10, 6.16 and 4.20]{gh}. Begin with $p=0$. If $f\in D$ and $x^d f\in\alpha D$ for $d\ge1$, then $f=\alpha g$ since the exterior algebra is free over the polynomial ring. The original conditions at other edges still hold for $g$. Indeed take the exterior difference for any such edge as a basis element. Test the ordinary powers $k$ and $k-1$ of the difference ideal on the parts without and with that basis element, respectively. Both conditions allow cancellation of $\alpha$. At the selected edge $g\in(x,\alpha,\theta_i-\theta_j)^{k-1}$, so $xg\in D$. On graded piece $k-1$ for the selected edge ideal, $s$ acts as $(-1)^{k-1}$ since the three differences change sign and the remaining coordinates can be taken invariant. Thus $sg-(-1)^{k-1}g\in D$. We obtain $xf\in\alpha D$ and $sf-(-1)^k f\in\alpha D$, as required for $H_0$.

\minorhead{Localization to fewer strands}
Induct on $r=|L|$. At each step first obtain $\operatorname{pd}_S D(L)\le r$ from the case of one fewer previous pair, by the increment proved below. For fixed $r\ge1$ use induction on $n$ to prove the two kernel assertions on $H_0$. Injectivity of multiplication by $\alpha$ on $D$ gives $\operatorname{pd}_S H_0\le r+1$. We must show vanishing of the $S$-submodules
\[
                   xH_0\cap\ker x,\qquad
                    H_0^{-\lambda_0}\cap\ker x .
\]
The second is a submodule since $s$ acts trivially on $S/(\alpha)$.

Localize at a prime omitting at least one $y$-difference. If it omits $\alpha$, then $H_0=0$ there. Otherwise group the $y_i$ by residue field value. The selected pair lies in one group and there are at least two groups. All conditions across groups disappear. Each group has an ideal of the same form $J_k$ and the matching pairs internal to it. The groups use disjoint variables, so the entire module is the localized tensor product over $\mathbb Q$ of the corresponding modules. Indeed intersections between groups equal products, as one sees by choosing vector space complements in each group. Exterior variables change only signs. Reduction modulo $\alpha$, multiplication by $x$ and the eigenspace decomposition for $s$ concern only the group containing the selected pair. It has fewer previous pairs or fewer strands, so both submodules vanish after tensor product and localization.

Their supports therefore lie on $y_1=\cdots=y_n$, of codimension $n-1\ge 2r+1>r+1$ since the previous pairs and the selected pair occupy $2r+2$ indices. Every fixed $x$-degree and exterior degree piece of $H_0$ has depth at least one at such primes by the projective dimension bound and Auslander--Buchsbaum. Considering associated primes rules out any nonzero submodule supported there. This proves the kernel assertions for $H_0$.

\minorhead{Repeated multiplication at the same pair}
The result for $H_0$ implies $\ker x^p=\ker x$ for every $p\ge1$. Projecting $D_p$ modulo $\alpha D$ gives
\[
       0\longrightarrow\alpha D_{p-1}\longrightarrow D_p
                            \longrightarrow x^p H_0\longrightarrow0 .
\]
Indeed if $x^p u+\alpha v$ projects to zero for $u\in D$, $v\in D_{p-1}$, then $xu\in\alpha D$ and $x^p u\in\alpha D_{p-1}$. Also $x^p H_0$ is a shift of $xH_0$. The first paragraph expresses $xH_0$ as a sum of shifts of direct summands of $H_0$, so its $S$-projective dimension is at most $r+1$. Successive applications of the exact sequence give this bound for every $D_p$, the desired increment on adding one pair. This also applies to $r=0$.

Finally reduce modulo $\alpha D_p$ to obtain
\[
       0\longrightarrow\alpha D_{p-1}/\alpha D_p
                  \longrightarrow H_p\longrightarrow x^pH_0\longrightarrow0 .
\]
The right term is $x$-torsion-free, whereas $x$ kills the left. Up to shift the left term is $D_{p-1}/(x,\alpha)D_{p-1}$ multiplied by $\alpha$. By the eigenvalues of generators $s$ acts here by $-\lambda_{p-1}=\lambda_p$. This proves the remaining assertions and closes the induction.
\end{proof}

\subsection{Calculation in the derived category of bimodules}

\begin{proof}[Proof of Theorem~\ref{eka:main}]
Start with $\mathrm{FT}_n^k$ by \cite[Theorem~6.16]{gh} and handle pairs of $L$ successively. On the new pair $\{i,i+1\}$ add full twists one at a time. Let $\gamma$ be the current braid with $p\ge0$ extra twists already on this pair. To agree with Lemma~\ref{eka:algebra}, temporarily let $L$ refer to previously treated pairs only. Suppose splitting identifies $\mathrm{HY}(\gamma)$ with $D_p$. The next calculation proves injectivity and a recursion for the image, which the lemma identifies.

\minorhead{Enlarged Hom complexes}
In the calculation of Section~\ref{ekr:sec} at $y_i=y_{i+1}$ take $C=\mathrm{FY}(\gamma)\bmod\alpha$, $B=P\otimes_{P^s}P$, $S'=S/(\alpha)$. Replace ordinary bimodule Hom by graded Hom in the derived category of bimodules as in \cite[Section~3.5]{gh}. At fixed Hochschild degree $a$ take $\operatorname{Ext}^a_{P\otimes P}$ term by term in all internal degrees. Then form the Hom complex with the Rouquier degree and the degrees of $y$ over $S'$. The sources $1$ and $B$ have zero differentials. All maps and compositions are in that derived category with $S'$ coefficients. The modules $1$ and $B$ have bounded free resolutions with finite terms, so adjoining formal variables commutes with these termwise computations.
Since the Soergel bimodules are free on both sides, derived tensor products on these objects still use the original tensor models. Equal curvatures give square-zero Hom differentials. Sum the homologies over all degrees and write
\[
                H=H^*\operatorname{Hom}(1,C),\qquad
                K=H^*\operatorname{Hom}(B,C).
\]
By \cite[Lemma~3.26]{gh} the first term gives specialized $y$-ified homology. Before specialization the chains are free over $S$ and multiplication by $\alpha$ is injective on $D_p$. Thus $H=H_p$ with all $T$-degrees still even. Left and right multiplication by $x$ agree on $K$, since we may compose the bimodule homotopy of Section~\ref{ekr:sec} also in the derived category. We keep internal and Hochschild degrees separate from Rouquier homological degree. In particular all structure maps below have Hochschild degree zero.

\minorhead{Three operators defined without central elements}
Retain $b:B\to1$, $b^*:1\to B$, $A:BC\to CB$ and $\widetilde\tau:FC\to CF$. The latter two are constructed entirely in ordinary curved bimodule complexes. The first part of Lemma~\ref{ekr:norm} uses only invertibility of $C$ and $FC\simeq CF$. Both still hold, including when the current pair already carries extra twists. Define
\[
                   I(h)=h b,\qquad N(u)=u b^*.
\]
Then $NI=2x$ and $IN=2x$, the latter by $b^*b=x_{\rm left}+x_{\rm right}$ and equality of left and right actions on $K$.

To express $\partial$ as a composite of bimodule maps introduce
\[
 \begin{split}
 d_2:B\to BB,\quad
      &a\otimes c\longmapsto a\otimes1\otimes c,\qquad
        d_3=(d_2 1_B)d_2,\\
 e:BB\to1,\quad
      &a\otimes f\otimes c\longmapsto a\,\delta(f)c,\qquad
       \delta(f_0+xf_1)=f_1\quad(f_0,f_1\in P^s).
 \end{split}
\]
Juxtaposition denotes tensor and composition outside parentheses reads right to left. Set
\begin{equation}\label{eka:partial}
 \partial(u)=(1_C e)\,(A1_B)\,(1_B u 1_B)\,d_3 .
\end{equation}
All fixed morphisms here are closed, so this operation is defined on homology classes. At $a=0$ it extracts the coefficient of $x$ in $A(1\otimes u)$ as in Section~\ref{ekr:sec}.

We verify
\[
               \partial x+x\partial=1,\qquad
                         N\partial I=1-\lambda_p s .
\]
For the first identity place the $x$ of $\partial(xu)$ on the right of $u$ and move it by right linearity of $A$ to the middle coordinate of $BB$ acted on by $e$. For $x\partial(u)$ use the rightmost coordinate of $e$. Since $\delta(xf)+x\delta(f)=f$, adding replaces $e$ by $b b$, the tensor product of the two multiplications. Now apply $(1_C b)A\simeq b1_C$ and $(b1_B b)d_3=1_B$.

For the second identity use conjugation from Lemma~\ref{ekr:norm}. The $BB$ components of $\iota,\pi$ are $d_2 b^*$ and $-e$ respectively, and $(1_B b1_B)d_3 b^*=d_2 b^*$. Thus by \eqref{eka:partial} the $B$ column contributes $-N\partial I$ to conjugation and the $1$ column still gives the identity. Even when $h$ has odd Hochschild degree no extra sign occurs, since its $T$-degree is even and both crossing columns have structure maps of Hochschild degree zero.

Conjugation is again a scalar multiple of $s$ with the same scalar in all Hochschild degrees. Indeed the two maps $FC\to CF$ compared here have tridegree zero and are proportional before choosing $h$. By the normalization in \cite[Theorem~6.5]{gh} the compatible commutation used for six strands applies also to the $k$th power of the full twist on $n$ strands. Apply the two-strand version to the $p$ extra twists of the current pair. Other factors are disjoint from the crossing, so by induction the splitting map identifies normalized conjugation with simultaneous permutation in the three sets of variables, inducing $s$ on $H$ modulo $\alpha$.
Test this on the product of all $y$-differences with current multiplicities. Its class has eigenvalue $\lambda_p$ and is nonzero, since removing one factor $\alpha$ would violate the ordinary power $k+p$ condition at the current edge, satisfied in exterior degree zero of $D_p$. As before $I$ kills this class by moving one full twist of the current pair to the end and precomposing with $b$. For $p=0$ perform the previous cyclic permutation on the last $n$-strand full twist. Conjugation thus fixes this class, forcing the scalar to be $\lambda_p$ and proving the second identity.

By Lemma~\ref{eka:algebra}, $1-\lambda_p s$ kills $\ker x$. As before this gives injectivity of $N$. If $Nu=0$ then $u=x\partial u$ and $g=N\partial u$ satisfies $xg=0$. Hence $0=N\partial I g=2g$ and $2u=Ig=0$.

\minorhead{Recursion for the image}
Set $\varepsilon=-\lambda_p$. Then
\begin{equation}\label{eka:range}
                        N(K)=H^\varepsilon+xH^\varepsilon .
\end{equation}
The second identity gives $H^\varepsilon\subset N(K)$ and $N$ commutes with $x$. Conversely,
\[
              Nu=N\partial(xu)+xN\partial u
                   =\tfrac12(1-\lambda_p s)Nu+xN\partial u .
\]
Thus $xN\partial u$ has eigenvalue $\lambda_p$. Since $sx=-xs$, it is $x$ times the $\varepsilon$-component of $N\partial u$. This proves \eqref{eka:range}.

Finally use the calculation of the two-column quotient complex for a two-strand full twist in the derived category. The short exact sequence splits termwise and remains so after termwise $\operatorname{Ext}^a$. Projection from the quotient complex to the first column followed by reduction modulo $\alpha$ is still a quasi-isomorphism, since the backward arrow is $\pm\alpha$ and the chains are free over $S$. Use the self-adjunction isomorphism
\[
           \operatorname{Hom}(B,C)\simeq\operatorname{Hom}(1,CB),
               \qquad u\longmapsto (u1_B)d_2 b^*
\]
in place of the central element expansion, including grading shifts according to our convention for $B$. Its inverse is $v\mapsto(1_C e)(v1_B)$. The two triangle identities follow directly from the dual bases $(1,x)$ and $(x,1)$ for $\delta$ over $P^s$, hence hold also in the derived category. Postcomposition with $1_C b$ gives $N$. Therefore splitting the last full twist and reducing modulo $\alpha$ on homology still factors as quotient projection followed by $N$.

Inclusion of the subcomplex followed by splitting acts on homology by multiplication by $\alpha$, so inclusion is injective on homology. The long exact sequence yields surjectivity onto quotient homology. By injectivity of $N$ the proof of injectivity in Section~\ref{ekr:sec} applies in all Hochschild degrees. The splitting image contains $\alpha D_p$, and its reduction in $D_p/\alpha D_p$ is exactly \eqref{eka:range}. This is the required recursion. By Lemma~\ref{eka:algebra} the latter space is $xH_p$. Thus the image is $\alpha D_p+xD_p=D_{p+1}$. This completes the induction for all pairs and all multiplicities.
\end{proof}

\section{One full twist with disjoint two-strand full twists}\label{esup:sec}

Retain $D(L)$ of Section~\ref{eka:sec}. When $k=1$ and every $p_e=1$, the product admits an intersection description suited to localization. Write $s_e$ for total contact, equal to two on $L$ and one otherwise.
The restriction to these multiplicities matters. In the polynomial
case with nested multiplicities, Ercan~\cite[Theorem~B]{erc} gives
counterexamples to the product formula of \cite[Conjecture~1.13(2)]{turner}
on at least $22$ strands.
\begin{thm}\label{esup:main}
For any $n$ and matching $L$ we have
\[
             D(L)=\mathcal J(s):=
         \bigcap_{i<j}(x_i-x_j,y_i-y_j,\theta_i-\theta_j)^{s_{ij}}.
\]
\end{thm}

\begin{proof}
The left side lies in the right side. We first reduce arbitrary $n$ to $n\le4$. Fix $x$-degree and exterior degree, so both modules are finitely generated over $S$. At a prime omitting some $y$-difference group the indices by residue field values of $y$. The tensor product decomposition of Lemma~\ref{eka:algebra} shows equality there if it holds on fewer strands. Indeed the conditions of different groups use disjoint variables, so intersection agrees with tensor product. Each matched pair across groups has difference ideal equal to the unit ideal after localization.

For $n\ge5$ and a prime $\mathfrak p$ containing all $y$-differences, that lemma bounds the depth of each fixed component on the left by at least
\[
       \operatorname{ht}\mathfrak p-|L|
           \ \ge\ n-1-\lfloor n/2\rfloor\ \ge\ 2.
\]
The right side is torsion-free as a submodule of a free module. A nonzero quotient would give a contradiction to the depth lemma after localization at any associated prime of the quotient. Thus only small ranks remain.

With no extra pairs the claim is the definition. For two strands use $(u,v,\theta)^2=(u,v)(u,v,\theta)$. For three and four strands only $(n,|L|)=(3,1),(4,1),(4,2)$ remain. We give the complete finite check.

\minorhead{Variables, regularity and degree bounds}
Set $x_n,y_n,\theta_n$ to zero simultaneously. Both sides arise by adjoining these three common variables to modules in difference variables, so one may check equality here. Write $m=n-1$, $b=|L|$ and $\delta=\binom n2+b$. Fix exterior degree $r$, giving each $x_i,y_i$ total degree one and exterior variables degree zero. Then
\[
                      \operatorname{reg}\mathcal J(s)^{[r]}\le\delta .
\]
Indeed this module lies in a finite rank free module. Reducing one edge multiplicity by one gives $M_e$ with $I_eM_e\subseteq\mathcal J(s)^{[r]}\subseteq M_e$. In the ring on the linear differences actually used, the $I_e$ sum to the homogeneous maximal ideal. Apply \cite[Corollary~3.7]{ds} inductively and adjoin any remaining variables by polynomial extension. For a single simple edge, decomposing according to presence of the exterior difference gives a linear ideal and a free module, the base case. Thus equality through total $x,y$-degree $\delta$ suffices. Interchanging the even variables preserves both conditions, so it suffices to test the full $y$-modules in $x$-degrees $a\le\lfloor\delta/2\rfloor$.

\minorhead{Required determinant degree}
The ambient module has $N=\binom{a+m-1}{m-1}\binom mr$ coordinates. For each edge choose the three corresponding differences as first coordinates of three bases. Write $d$ for the exponent of its $x$-difference and $\epsilon=1,0$ according as the exterior monomial contains the first exterior basis vector or not. This coordinate in every row is divisible by the $y$-difference to power $(s_e-d-\epsilon)_+$. Base change has nonzero constant determinant and differences from distinct edges are pairwise coprime. Thus a nonzero determinant of $N$ rows has $y$-degree at least
\[
 B=\binom{m-1}{r}
   \left(\delta\binom{a+m-2}{m-2}+b\binom{a+m-3}{m-2}\right)
      +\binom{m-1}{r-1}b\binom{a+m-2}{m-2}.
\]
Omit the second binomial coefficient in parentheses for $a=0$, and take out-of-range binomials as zero. If we find $N$ rows in $D(L)$ with nonzero determinant of degree $B$, it is a nonzero constant times all forced factors. Replacing a row with any element of $\mathcal J(s)$ preserves divisibility by those factors. Cramer's rule then proves these rows generate $\mathcal J(s)$.

\minorhead{Verification}
Choose one constant column and $m$ nonconstant monomial columns $x^i y^j\theta^\epsilon$ with $i+j\le m$. Take distinct even columns and allow repetitions among the odd columns. Sum over all assignments to branches with permutation signs, including signs from reordering exterior variables. The polynomial vanishes on coincidence of two branches and hence belongs to $J_1$. Multiply by one $x$- or $y$-difference per extra edge and set the last variables to zero as above. Also allow previously selected rows times an $x$ variable or multiplied on the right by an exterior variable. Evaluate at $y=(1,2,\ldots,m,0)$ modulo $65521$, retaining independent rows in increasing $y$-degree. Each candidate has an integer homogeneous lift. For linear combinations of rows we may still fill the degree by powers of $y_1$ as in Section~\ref{neg:check}.

The command \texttt{python3 sup.py} checks that $N$ rows with total degree $B$ are selected for each $a,r$. These total degrees are listed in columns indexed by $a$, with each entry ordered by $r=0,\ldots,m$.
{\small
\[
\begin{array}{c|ccccc}
 (n,b)&0&1&2&3&4\\\hline
 (3,1)&4,5,1&5,6,1&5,6,1&-&-\\
 (4,1)&7,15,9,1&15,32,19,2&23,49,29,3&31,66,39,4&-\\
 (4,2)&8,18,12,2&18,40,26,4&28,62,40,6&38,84,54,8&48,106,68,10
\end{array}
\]}
This verifies all small ranks and finishes the induction.
\end{proof}

\section*{Acknowledgements}

This work was partially supported by the Fundamental and Interdisciplinary Disciplines Breakthrough Plan of the Ministry of Education of China (No.\ JYB2025XDXM118) and the National Natural Science Foundation of China under Grant Nos.\ 92464301 and U25A6023.

The authors acknowledge the use of AI tools for exploratory discussions, language refinement, and assistance with the Lean~4 formalization during the preparation of this work.

\clearpage
\appendix
\section{Finite calculations}\label{app:calculations}
Save the listings under the indicated filenames in a common directory. The Python programs use the standard library and the independent C++ program uses C++17. Leave assertions enabled. All checks use exact arithmetic.
\subsection*{\texttt{lower.py}}
\begin{Verbatim}[fontsize=\scriptsize]
"""Independent determinant lower bounds, Python 3.10+ standard library.
Run without -O. The only nonzero evaluations needed are certified modulo P.
"""
from itertools import combinations, permutations
from math import comb, isqrt

P=65521
assert __debug__
assert all(P%d for d in range(2,isqrt(P)+1))
Y=(1,2,3,4,5)
# x6=y6=0. All x exponents fit in a nibble.
def mons(d,k=5):
    if k==1:
        yield d
    else:
        for i in range(d+1):
            for m in mons(d-i,k-1):
                yield 16*m+i

# Gaussian elimination. Pack an array in a nonnegative integer, one 48-bit
# digit per entry. On input each digit is <P. A normalized pivot has digits
# <P, so no carry occurs during the at most 715 additions to a row.
bits=48
mask=(1<<bits)-1
def insert(basis,row,b):
    r=len(row)
    assert r<=715 and P+715*P*P<1<<bits
    x=int.from_bytes(b''.join((g%P).to_bytes(6,'little') for g in row),'little')
    for i in range(r):
        a=(x&mask)%P
        if a:
            if i not in basis:
                inv=pow(a,-1,P)
                v=[0]*i+[((x>>(bits*j))&mask)*inv%P for j in range(r-i)]
                assert v[i]==1
                packed=int.from_bytes(b''.join(g.to_bytes(6,'little') for g in v[i:]),'little')
                basis[i]=(packed,b,v)
                return
            pivot,c,_=basis[i]
            assert c<=b
            x+=(P-a)*pivot
        x>>=bits

perms=[(w,(-1)**sum(u>v for k,u in enumerate(w) for v in w[k+1:]))
       for w in permutations(range(5))]
def seeds():
    # Columns: constant, then nonconstant monomials of total degree <=5.
    # The optional staircase cut only reduces the set of candidates.
    cols=[(i,k-i) for k in range(1,6) for i in range(k+1)]
    for C in combinations(cols,5):
        if any(i+j>t for t,(i,j) in enumerate(C,1)):continue
        d=sum(i for i,j in C)
        if d>9:continue
        b=sum(j for i,j in C)
        h={}
        for w,sign in perms:
            m=0
            for i,k in enumerate(w):
                u,v=C[k]
                m+=u<<(4*i)
                sign=sign*Y[i]**v
            h[m]=h.get(m,0)+sign
        for s in range(8):
            t=s.bit_count()
            if d+t>9:continue
            q=h
            for k in range(3):
                if (s>>k)&1:
                    p={}
                    for m,v in q.items():
                        e=m+(1<<(8*k))
                        p[e]=p.get(e,0)+v
                        if k!=2:
                            e=m+(1<<(8*k+4))
                            p[e]=p.get(e,0)-v
                    q=p
            # Factors y_ij omitted are nonzero scalars of total degree 3-t.
            yield d+t,b+3-t,q

def check():
    pols={}
    for d,b,q in seeds():
        pols.setdefault((d,b),[]).append(q)
    basis={}
    for d in range(10):
        prev=basis
        basis={}
        mon=list(mons(d))
        assert len(mon)==comb(d+4,4)
        idx={m:i for i,m in enumerate(mon)}
        for b in range(19):
            for _,w,row in prev.values():
                if w!=b:continue
                for i in range(5):
                    g=[0]*len(mon)
                    for m,c in zip(old,row):
                        if c:g[idx[m+(1<<(4*i))]]=c
                    insert(basis,g,b)
            for q in pols.get((d,b),[]):
                insert(basis,[q.get(m,0) for m in mon],b)
            if len(basis)==len(mon):break
        old=mon
        assert len(basis)==len(mon)
        B=[b for _,b,_ in basis.values()]
        expected=18*comb(d+3,3)+3*comb(d+2,3)
        assert sum(B)==expected+int(d==5)
        print('a',d,'rank',len(B),'degree',sum(B),'target',expected,
             [(b,B.count(b))for b in sorted(set(B))],flush=True)

if __name__=='__main__':check()
\end{Verbatim}
\subsection*{\texttt{rank90.py}}
\begin{Verbatim}[fontsize=\scriptsize]
"""Independent Q-rank by primitive integer row reduction, no packages."""
from itertools import permutations
from math import gcd



def tuples(k,d):
    if k==1:
        yield (d,)
    else:
        for t in range(d+1):
            for u in tuples(k-1,d-t):
                yield (t,)+u


def columns(last=0,sm=0,wt=0,I=()):
    # Least index origin at (x_6,y_6)=(0,0) forces a constant column.
    # The remaining five columns have total x-degree <=5 and y-degree <=9.
    if len(I)==5:
        yield sm,wt,I
        return
    for q in range(last+1,60):
        i,j=divmod(q,10)
        if sm+i<=5 and wt+j<=9:
            yield from columns(q,sm+i,wt+j,I+((i,j),))


def put(M,v):
    for h in range(len(v)):
        p=v[h]
        if p:
            b=M.get(h)
            if b is None:
                k=gcd(*v)
                M[h]=[a//k for a in v]
                return
            d=gcd(p,b[h])
            q=b[h]//d
            p//=d
            v=[q*a-p*c for a,c in zip(v,b)]
            d=gcd(*v)
            if d>1:
                v=[a//d for a in v]


def lift(a,i):
    return a[:i]+(a[i]+1,)+a[i+1:]


def check(y):
    assert len(y)==len(set(y))==5 and 0 not in y
    ncols=0
    graphs=[[] for _ in range(10)]
    mon=list(tuples(5,5))
    assert len(mon)==126
    ix={a:i for i,a in enumerate(mon)}
    perms=[(w,(-1)**sum(i<j and w[i]>w[j] for i in range(5) for j in range(5)))
           for w in permutations(range(5))]
    for d,b,J in columns():
        ncols+=1
        det={}
        for w,sign in perms:
            e=tuple(J[w[k]][0] for k in range(5))
            v=sign
            for k in range(5):
                v*=y[k]**J[w[k]][1]
            det[e]=det.get(e,0)+v
        det={e:v for e,v in det.items() if v}
        for t in range(8):
            z=t.bit_count()
            if z+d>5 or b+3-z>9:
                continue
            # Omitted nonzero scalar from the three unselected y-differences.
            h=det
            for i in range(3):
                if (t>>i)&1:
                    u={}
                    for e,v in h.items():
                        a=lift(e,2*i)
                        u[a]=u.get(a,0)+v
                        if i!=2:
                            a=lift(e,2*i+1)
                            u[a]=u.get(a,0)-v
                    h={e:v for e,v in u.items() if v}
            for k in tuples(5,5-d-z):
                row=[0]*126
                for e,v in h.items():
                    row[ix[tuple(x+p for x,p in zip(e,k))]]=v
                graphs[b+3-z].append(row)
    M={}
    print('y',y,'all determinant choices',ncols)
    for b in range(10):
        for v in graphs[b]:
            put(M,v)
        print('y-degree',b,'new rows',len(graphs[b]),'cumulative Q-rank',len(M))
    assert len(M)==90


if __name__=='__main__':
    check((1,-1,2,-2,3))
    check((1,2,3,4,5))
\end{Verbatim}
\subsection*{\texttt{extra\_low.cpp}}
\begin{Verbatim}[fontsize=\scriptsize]
// Independent product determinant certificate.  C++17.  At most 715 columns.
#include <algorithm>
#include <array>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <map>
#include <numeric>
#include <vector>
using namespace std;
using M = array<int, 5>;
constexpr int p = 1009;
constexpr M y = {2,5,7,11,3};
struct Space {
    map<M, int> bin;
    vector<M> mons;
    vector<vector<int>> rows;
    vector<int> degree;
    int rank=0, W=0;
    void enumerate(int i,int n,M m) {
        if(i==4) {
            m[i]=n;
            bin[m]=mons.size();
            mons.push_back(m);
            degree.push_back(-1);
            rows.emplace_back();
        } else for(int k=0;k<=n;++k) {
            m[i]=k;
            enumerate(i+1,n-k,m);
        }
    }
    void push(map<M,int> const& row, int cost) {
        if(rank==(int)mons.size())return;
        vector<int> z(mons.size());
        for(auto& [m,c]:row) z[bin.at(m)]=((c%p)+p)%p;
        for(int j=int(mons.size())-1; j>=0; --j) {
            int a=z[j]%p;
            if(a==0)continue;
            if(degree[j]<0) {
                int r=1;
                while((a*r)%p!=1) ++r;
                assert(r<p);
                for(int k=0;k<=j;++k) z[k]=(z[k]%p)*r%p;
                z.resize(j+1);rows[j]=move(z);degree[j]=cost;
                ++rank; W+=cost;
                return;
            }
            for(int k=0;k<j;++k) z[k]+=(p-a)*rows[j][k];
        }
    }
} L[10];
int binom3(int n) {return n*(n-1)*(n-2)/6;}
int main(){
    for(int i=2;i*i<=p;++i)assert(p%i);
    vector<pair<int,int>> all;
    for(int a=0;a<=5;a++)for(int b=0;b<=5-a;b++)if(a+b)all.emplace_back(a,b);
    for(int d=0;d<=9;d++) L[d].enumerate(0,d,M{});
    vector<int> pick(all.size());
    fill(pick.end()-5,pick.end(),1);
    vector<map<M,int>> C[10][19];
    do{
        int a=0,b=0,h=0;
        M A{},B{};
        for(int i=0;i<int(all.size());++i)if(pick[i]) {
            A[h]=all[i].first; B[h]=all[i].second;
            a+=A[h];b+=B[h];++h;
        }
        if(a>9||a+b>15)continue;
        map<M,int> f;
        M w={0,1,2,3,4};
        do {
            int c=1; M z{};
            for(int i=0;i<5;++i) {
                z[i]=A[w[i]];
                for(int j=0;j<i;++j)if(w[j]>w[i])c=-c;
                for(int j=0;j<B[w[i]];++j)c=c*y[i]%p;
            }
            f[z]=(f[z]+c)%p;
        }while(next_permutation(w.begin(),w.end()));
        for(int mask=0;mask<8;++mask) {
            int t=__builtin_popcount(unsigned(mask));
            if(a+t>9)continue;
            map<M,int> g=f;
            for(int i=0;i<3;i++)if(mask&(1<<i)){
                map<M,int> u;
                for(auto& [m,v]:g) {
                    M x=m; ++x[2*i]; u[x]+=v;
                    if(i!=2) {x=m; ++x[2*i+1];u[x]-=v;}
                }
                g.swap(u);
            }
            C[a+t][b+3-t].push_back(move(g));
        }
    }while(next_permutation(pick.begin(),pick.end()));
    int low=0;
    for(int d=0;d<=9;++d) {
        auto& T=L[d];
        for(int b=0;b<=18;b++) {
            for(auto& f:C[d][b])T.push(f,b);
            if(d==0)continue;
            auto& Q=L[d-1];
            for(int j=0;j<(int)Q.rows.size();++j)if(Q.degree[j]==b)for(int k=0;k<5;++k){
                map<M,int> h;
                for(int u=0;u<=j;++u) if(Q.rows[j][u]){
                    M m=Q.mons[u];++m[k];
                    h[m]=Q.rows[j][u];
                }
                T.push(h,b);
            }
        }
        int want=18*binom3(d+3)+3*binom3(d+2);
        cout<<"d="<<d<<" dimension="<<T.rank<<" detdeg="<<T.W<<" target="<<want;
        if(d>=6){
            assert(T.W==want&&T.rank==(int)T.mons.size());
            int n=0;
            for(int b:T.degree)if(b<=5)n+=(9-b)*(8-b)*(7-b)*(6-b)/24;
            low+=n*(d==9?1:d==7?6:-4);
            cout<<" component(*,5)="<<n;
        }
        cout<<endl;
    }
    cout<<"free cumulative lower bound "<<low<<endl;
    assert(low==91);
}
\end{Verbatim}
\subsection*{\texttt{intermediate.py}}
\begin{Verbatim}[fontsize=\scriptsize]
"""Two intermediate certificates using the same lower-bound verification."""
from pathlib import Path
s = Path(__file__).with_name("lower.py").read_text()
for pairs in (1,2):
    a = s
    for x,y in [('range(8)','range(1<<pairs)'),('b+3-t','b+pairs-t'),
                ('range(10)','range(9)'),
                ('18*comb(d+3,3)+3*comb(d+2,3)','(15+pairs)*comb(d+3,3)+pairs*comb(d+2,3)'),
                ('expected+int(d==5)','expected')]:
        assert a.count(x)==1
        a=a.replace(x,y)
    print('pairs',pairs)
    exec(compile(a, 'lower_variant','exec'), {'pairs':pairs, '__name__':'__main__'})
\end{Verbatim}
\subsection*{\texttt{sup.py}}
\begin{Verbatim}[fontsize=\scriptsize]
"""Super-alternant certificates in three and four strands. Python 3.10+."""
from itertools import combinations_with_replacement, combinations, product, permutations
from math import comb, isqrt
from collections import defaultdict
P=65521
assert __debug__ and all(P%a for a in range(2,isqrt(P)+1))

def expns(a,m):
    if m==1:
        yield (a,)
    else:
        for i in range(a+1):
            for e in expns(a-i,m-1): yield (i,)+e

def sign(w):
    return (-1)**sum(x>y for j,y in enumerate(w) for x in w[:j])
def wedge_sign(v,w):
    return 0 if set(v)&set(w) else (-1)**sum(i>j for i in v for j in w)

def gen(n,t,cut):
    m=n-1
    Y=tuple(range(1,n))
    # Project all three last variables to zero. The constant column must be unique.
    cols=[(i,h-i,c)for h in range(n)for i in range(h+1) for c in (0,1) if h or c]
    perms=[(w,sign(w)) for w in permutations(range(m))]
    pairs=list(range(t))
    for C in combinations_with_replacement(cols,m):
        even=[c for c in C if not c[2]]
        if len(set(even))!=len(even): continue
        a0=sum(p for p,q,c in C)
        b0=sum(q for p,q,c in C)
        if a0>cut:continue
        pol=defaultdict(int)
        for w,s in perms:
            I=[j for j,k in enumerate(w) if C[k][2]]
            s*=sign([w[j] for j in I])
            for j,k in enumerate(w): s*=Y[j]**C[k][1]
            pol[tuple(C[k][0]for k in w),tuple(I)]+=s
        pol={u:c%P for u,c in pol.items() if c%P}
        if not pol:continue
        for mask in range(1<<t):
            a=a0+mask.bit_count()
            b=b0+t-mask.bit_count()
            if a>cut:continue
            g=pol
            for edge in pairs:
                if mask>>edge&1:
                    h=defaultdict(int)
                    for (e,I),u in g.items():
                        for j in (2*edge,2*edge+1):
                            if j>=m:continue
                            f=list(e);f[j]+=1
                            h[tuple(f),I]+=(-1)**j*u
                    g=h
            # The y differences not selected are invertible at the sample.
            yield a,b,sum(c[2] for c in C),g

def insert(row,bas,b):
    for i,c in enumerate(row):
        c%=P
        if not c:continue
        if i in bas:
            v=bas[i][1]
            for j in range(i,len(v)):row[j]-=c*v[j]
        else:
            u=pow(c,-1,P)
            bas[i]=(b,[d*u%P for d in row])
            return

def test(n,t):
    m=n-1
    cut=(comb(n,2)+t)//2
    G=defaultdict(list)
    for a,b,r,g in gen(n,t,cut):G[a,r].append((b,g))
    bases={}
    for a in range(cut+1):
        for r in range(m+1):
            vec=[(e,I)for e in expns(a,m)for I in combinations(range(m),r)]
            N=len(vec)
            idx={v:i for i,v in enumerate(vec)}
            def rows():
                for b,g in G[a,r]:
                    yield b,[g.get(v,0)for v in vec]
                for da,dr in [(0,1),(1,0)]:
                    if a<da or r<dr:continue
                    vs,bs=bases[(a-da,r-dr)]
                    for b,w in bs.values():
                        for i in range(m):
                            v=[0]*N
                            for (e,I),s in zip(vs,w):
                                if not s: continue
                                if da:
                                    f=list(e);f[i]+=1
                                    v[idx[tuple(f),I]]=s
                                elif i not in I:
                                    v[idx[e,tuple(sorted(I+(i,)))]]=s*wedge_sign(I,(i,))
                            yield b,v
            bas={}
            for b,v in sorted(rows(),key=lambda z:z[0]):
                insert(v,bas,b)
                if len(bas)==N:break
            assert len(bas)==N
            bases[a,r]=(vec,bas)
            B0=(comb(n,2)+t)*comb(a+m-2,m-2)+t*(comb(a+m-3,m-2) if a else 0)
            B1=t*comb(a+m-2,m-2)
            B=B0*comb(m-1,r)+B1*(comb(m-1,r-1) if r else 0)
            total=sum(b for b,v in bas.values())
            print(n,t,a,r,N,B,total,flush=True)
            assert B==total
if __name__=='__main__':
    for n,t in [(3,1),(4,1),(4,2)]:test(n,t)
\end{Verbatim}

\section{The formal development}\label{app:lean}

The \href{https://github.com/intern233/ors-plane-curves-homfly-homology}{accompanying Lean~4 development}
includes proofs of the numbered results in this paper. The entry point for
Theorem~\ref{intro:main} is \path{ORS.P0181.paper} in
\path{R181/PaperMain.lean}. The theorem identifies the link of the
six-branch germ with the closure of the stated braid, computes the
Milnor number, and compares the two series. The calculation uses $q$ as
the power series variable for ORS and $q^{1/2}$ for KT. The introductory
theorem restates Corollary~\ref{os:exactdiff}. The formal proofs sometimes
use different arguments to reach the same statements.

\subsection{A coefficient before specialization}
One can see the failure of~\eqref{os:ors} in a single tridegree.
For $b\geq 0$, consider the coefficient of $a^{30}q^{-4+2b}t^{17}$
in the original unreduced grading. Multiplication by $(q/a)^{30}$
takes this monomial to $a^0q^{26+2b}t^{17}$. The declaration
\path{ORS.P0181.literal} in \path{R181/PaperWitness.lean}
gives the following two equalities in these degrees.
\[
 \begin{aligned}
 [a^{30}q^{-4+2b}t^{17}]\,
   \overline{\mathcal P}_{K_C,\mathrm{ORS}}(a,q,t)&=1,\\
 \sum_i (-1)^{i+17}\dim_{\mathbb Q}
   \operatorname{Gr}^W_{17}H^i_c(\mathcal H^{13+b,0};\mathbb Q)&=0.
 \end{aligned}
\]
The argument for the second equality is independent of the diagonal
specialization. For this six-branch germ, \path{ordinary_tate} in
\path{CohBranchPaneOrdinary.lean} decomposes the ordinary Hilbert scheme
into finitely many strata for each colength $\ell$ and computes their
classes in the subring generated by the affine line.
The transfer to the original parameter space in \path{CohBranchRowScheme.lean}
gives $[\mathcal H^{\ell,0}]=p_\ell([\mathbb A^1])$ in the Grothendieck
ring of complex varieties for some $p_\ell\in\mathbb Z[X]$.
Applying the virtual weight polynomial gives $p_\ell(t^2)$, whose odd
coefficients vanish. This proves vanishing of the alternating sum,
without asserting vanishing of each graded piece. Taking $b=0$ suffices.

\subsection{Mathematical models}
The geometric calculation uses reduced incidence schemes in finite
jet spaces. The formalization constructs the weight filtration on
compactly supported rational Alexander--Spanier cohomology by descent
from smooth projective cubical resolutions. The comparison with
Deligne weights needed here is numerical. Both virtual weight polynomials
are additive and multiplicative. On a smooth projective variety they
give the Betti polynomial by purity and the agreement of Alexander--Spanier
and singular cohomology there. Smooth projective classes generate the
Grothendieck ring in characteristic zero \cite[Theorem~3.1]{bit}, so these
values determine the measure, as in \path{PaperWeights.lean}. This argument
requires no identification of individual mixed Hodge structures.

For the link we use the Rouquier--Hochschild definition with the grading
conversion of \cite[Appendix~A]{kt}. The formalization uses a diagonal
resolution to compute graded Ext for the Rouquier complex. It compares
the graded ranks under changes of presentation. The computations with
the splitting map use specified complexes. The comparison concerns graded
dimensions, with no separate equivalence to a matrix factorization model
required. For the Quot calculation we use the partial flag characterization
of \cite[Proposition~3.1 and Corollary~3.5]{kt}. Pairings with products
of complete homogeneous symmetric functions determine the characteristic.
The development verifies the flag formulas and this uniqueness without
separately constructing the Springer action.

\clearpage
\subsection{Guide to the proofs}
The following files in \path{R181/} give starting points for the main
arguments. The
\href{https://github.com/intern233/ors-plane-curves-homfly-homology/blob/main/R181/MANUSCRIPT.md}{statement index}
gives the declaration names and grading conventions for each result.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Result & Calculation & Lean file\\
\midrule
\ref{intro:main} & The six-branch counterexample & \path{PaperMain.lean}\\
\ref{os:special}--\ref{os:z} & Specialization for smooth branches & \path{PaperGeometry.lean}\\
\ref{neg:main}, \ref{neg:data} & Nonfreeness and the rank computation & \path{Obstruction.lean}\\
\ref{neg:det} & Homogeneous determinants & \path{DetCriterion.lean}\\
\ref{neg:Tor} & The exceptional positive Tor group & \path{SpectralPiece.lean}\\
\ref{neg:prod} & Intersection and product of ideals & \path{ProdSix.lean}\\
\ref{exlink:main}--\ref{exlink:ten} & Parity for the two families & \path{CycleGradeDerivedExlink.lean}\\
\ref{exlink:prod} & The splitting in exterior degree zero & \path{PaperQuotientSplit.lean}\\
\ref{ekr:main} & Specialization and the odd generator & \path{KoszulConclusion.lean}\\
\ref{ekr:norm} & The norm and restriction operators & \path{CycleGradeNormSix.lean}\\
\ref{os:krfail} & The coefficient inequalities & \path{PaperFamilyTests.lean}\\
\ref{os:kt4fail} & Hall pairings and nested Quot schemes & \path{KTHallFamilyKT.lean}\\
\ref{os:exactdiff} & Laurent coefficients and the exact series & \path{PaperExact.lean}\\
\ref{eka:main} & The exterior action and product formula & \path{ThetaExtFull.lean}\\
\ref{eka:algebra} & Eigenspaces and projective dimension & \path{EkaAll.lean}\\
\ref{esup:main} & The matching calculation & \path{CycleGradeSupSplitAll.lean}\\
\bottomrule
\end{tabularx}
\end{center}

For a short route through the six-branch example, start with
\path{PaperWitness.lean}. Its two coefficients are expressed using a
graded vector space over $\mathbb C$ and a finite sum of rational Betti
numbers with weights. For the exact series, \path{PaperExact.lean}
assembles the even part and the odd generator. At $t=q^{-1}$ the
extra terms start at $q^{10}$ and $q^9$, respectively. Each repeats
in steps of two, so together they contribute one in every degree
from nine onwards.

The project uses Lean~4.33.1 and a pinned version of Mathlib. The
\href{https://github.com/intern233/ors-plane-curves-homfly-homology/blob/092e6cef4191a8d3084a014605dee8d6ed1d21ae/R181/modules.tsv}{source manifest}
records a checksum and the direct imports of each of the 7,251 Lean
files. The Lean files in this edition agree with that manifest.
The verifier checks the sources, rebuilds the modules, and collects
the axioms of all project declarations. The only axioms found are
\path{propext}, \path{Classical.choice} and \path{Quot.sound}.
The optional kernel replay checks the proof terms with only the
external libraries preloaded. The proofs of the finite calculations
use certificates checked in Lean and do not call the programs of
Appendix~\ref{app:calculations}.

\end{document}